\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{mathtools,amssymb,amsthm,enumitem}
\setlist[enumerate,1]{leftmargin=*,labelsep=.7em,beginpenalty=10000}
\usepackage[unicode,colorlinks=false,pdfborder={0 0 1},linkbordercolor={1 0 0},
  citebordercolor={0 1 0},urlbordercolor={0 1 1}]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{bookmark}
\makeatletter
\renewcommand*{\l@section}{\@tocline{1}{3pt}{1pc}{}{\bfseries}}
\renewcommand*{\l@subsection}{\@tocline{2}{0pt}{2.5pc}{5pc}{\small}}
\makeatother
\newcommand*{\Z}{\mathbb{Z}}
\newcommand*{\R}{\mathbb{R}}
\newcommand*{\Nzero}{\Z_{\ge 0}}
\newcommand*{\EmptySet}{\emptyset}
\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\newcommand*{\yoopenball}[3]{\mathrm{U}(#1,#2;#3)}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\Met}{Met}
\DeclareMathOperator{\CPM}{CPM}
\newcommand*{\yometdis}[1]{\mathcal{D}_{#1}}
\newcommand*{\restr}{\mathord{\upharpoonright}}
\newcommand*{\MetricSpace}[2]{(#1,#2)}

\newcommand{\tuni}{\tau_{\mathrm u}}
\newcommand{\tco}{\tau_{\mathrm{ko}}}
\newcommand{\tpt}{\tau_{\mathrm p}}
\newcommand{\ptcl}[1]{\cl_{\mathrm p}(#1)}
\newcommand{\rstr}[2]{#1\restr_{#2}}
\newcommand{\indices}{\Nzero}
\newcommand{\truncdist}[1]{\widehat{\mathcal{D}}_{#1}}
\newcommand{\metfam}[1]{\mathrm{#1}}
\newcommand{\pairdist}[1]{\delta_{#1}}
\newcommand{\restrdist}[1]{\sigma_{#1}}
\newcommand{\contfunc}[2]{\mathrm{C}(#1,#2)}
\newcommand{\supnorm}[2]{\norm{#1}_{\infty,#2}}
\newcommand{\uniformdist}[1]{u_{#1}}
\newcommand{\envelope}[1]{\rho[#1]}
\newcommand{\restalpha}[1]{\alpha_{#1}}
\newcommand{\curvelength}[1]{L_{#1}}
\newcommand{\discrete}{d_{\mathrm{dis}}}
\newcommand{\condname}[1]{\textnormal{\textbf{#1.}}\enspace\ignorespaces}
\newenvironment{equivconds}
  {\begin{enumerate}[label=\textup{(\roman*)},ref=\textup{(\roman*)}]}
  {\end{enumerate}}
\newenvironment{acknowledgements}{\par\medskip\noindent\textbf{Acknowledgements.}\enspace\ignorespaces}{\par}
\newenvironment{useofai}{\par\medskip\noindent\textbf{Use of AI.}\enspace\ignorespaces}{\par}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\makeatletter
\@ifundefined{Hy@theorem@makelinktarget}{}{%
\IfSocketExistsTF{refstepcounter/target}{%
  \NewSocketPlug{refstepcounter/target}{paper/theorem-heading}{%
    \AssignSocketPlug{refstepcounter/target}{hyperref}%
    \hyper@makecurrent{\@currentcounter}%
    \global\let\Hy@dth@currentHref\@currentHref
    \Hy@theorem@makelinktarget{\Hy@dth@currentHref}}%
  \AddToHook{cmd/@thm/before}{%
    \AssignSocketPlug{refstepcounter/target}{paper/theorem-heading}}%
}{}%
}
\renewenvironment{proof}[1][\proofname]{%
  \par\pushQED{\qed}\normalfont\topsep6\p@\@plus6\p@\relax
  \trivlist\item[\hskip\labelsep{\normalfont\bfseries #1.}]\ignorespaces
}{\popQED\endtrivlist\@endpefalse}
\makeatother
\newcommand*{\papertitle}{A note on compact subsets in moduli spaces of metrics}
\title{\papertitle}
\author{Yoshito Ishiki}
\address{Department of Mathematical Sciences\\Tokyo Metropolitan University\\Minami-osawa, Hachioji, Tokyo 192-0397, Japan}
\email{ishiki-yoshito@tmu.ac.jp}
\date{}
\hypersetup{pdftitle={\papertitle},pdfauthor={Yoshito Ishiki}}

\begin{document}
\raggedbottom
\begin{abstract}
We characterize relatively compact families of admissible metrics on a metrizable space in two topologies. In the uniform topology, relative compactness is equivalent to total boundedness together with a separation condition. For each point and each of its proper open neighborhoods, the distance from the point to the complement must have a positive lower bound independent of the metric. In the compact-open topology, we require an admissible metric as a common upper bound and the following separation condition. For every point $x$, every open neighborhood $U$ of $x$, and every sequence $\{y_j\}_{j\ge 0}$ outside $U$, there is a nonnegative integer $N$ such that for each metric $d$ in the family we have $d(x,y_j)\ge 2^{-j}$ for some $0\le j\le N$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:intro}
Let
$X$
be a set.
A map
$d\colon X^2\to[0,\infty)$
is called a \emph{metric} on
$X$
if it is symmetric,
satisfies the triangle inequality,
and satisfies
$d(x,y)=0\iff x=y$
for every pair
$x,y\in X$.
We call
$d(x,y)$
the \emph{distance} between
$x$
and
$y$
with respect to
$d$.

Let
$X$
be a metrizable space.
A metric on
$X$
is said to be \emph{admissible} if it generates the topology of
$X$.
We denote by
$\Met(X)$
the set of all admissible metrics on
$X$.
If
$d,e\in\Met(X)$
and
$d(x,y)\ne e(x,y)$
for some
$x,y\in X$,
then
$d$
and
$e$
are distinct points of
$\Met(X)$
even when
$\MetricSpace{X}{d}$
and
$\MetricSpace{X}{e}$
are isometric.

Since each
$d\in\Met(X)$
is continuous on
$X^2$,
we can consider both uniform convergence on
$X^2$
and uniform convergence on each compact subset of
$X^2$.
In either case,
the distance between two distinct points may tend to zero.
Even if the limit
$p$
is a metric,
there may exist a point
$x\in X$,
a neighborhood
$U$
of
$x$,
and a sequence
$\{y_n\}_{n\in\indices}$
in
$X\setminus U$
such that
$p(x,y_n)\to0$.
Here
$\indices=\{0,1,2,\ldots\}$.
In the present paper we characterize the relatively compact subsets of
$\Met(X)$
in each of the two topologies.

For a noncompact locally compact separable metrizable space
$X$,
Koshino studied the compact-open topology on the space of metrics on
$X$
that extend to admissible metrics on its one-point compactification.
Koshino also exhibited a continuous metric on
$[0,1)$
that fails to induce the usual topology (see \cite[arXiv v1, Section~1, Example~1]{KoshinoCompactOpen}).
A sequence in
$[0,1)$
converging to
$1$
in the real line converges to
$0$
with respect to this metric.

\subsection{The two topologies and basic notation}
To study limits of admissible metrics,
we first allow the distance between distinct points to be zero.
A map
$p\colon X^2\to[0,\infty)$
is called a \emph{pseudometric} on
$X$
if it is symmetric,
satisfies the triangle inequality,
and satisfies
$p(x,x)=0$
for all
$x\in X$.
We denote by
$\CPM(X)$
the set of all pseudometrics on
$X$
that are continuous on
$X^2$.
For
$p,q\in\CPM(X)$,
we put
\begin{equation}\label{eq:uniform}
 \yometdis{X}(p,q)=\sup_{x,y\in X}\abs{p(x,y)-q(x,y)},\qquad
 \truncdist{X}(p,q)=\min\{1,\yometdis{X}(p,q)\}.
\end{equation}
Then
$\yometdis{X}$
is an \emph{extended metric},
which may take the value
$+\infty$,
and
$\truncdist{X}$
is a metric on
$\CPM(X)$.
We denote by
$\tuni$
the \emph{uniform topology} induced by
$\truncdist{X}$.

For topological spaces
$Y$
and
$Z$,
we denote by
$\contfunc{Y}{Z}$
the set of all continuous maps from
$Y$
to
$Z$.
We denote by
$\tco$
the topology on
$\CPM(X)$
induced by the \emph{compact-open topology} on
$\contfunc{X^2}{\R}$.
This is the topology of uniform convergence on each compact subset of
$X^2$
(see \cite[Theorem~46.8]{MunkresTopology}).
We shall use uniform convergence on
$C^2$
for compact subsets
$C$
of
$X$.
We use the same symbols for the induced topologies on
$\Met(X)$.
The empty family is compact in both topologies.
If
$X=\EmptySet$,
then the only element of
$\Met(X)$
is the empty map.

The author proved that
$(\Met(X),\tuni)$
is a Baire space for every metrizable space
$X$
(see \cite[arXiv v3, Theorem~1.3]{IshikiBaire}).
For a locally compact separable metrizable space
$X$,
Koshino proved that
$(\Met(X),\tco)$
is a Baire space if and only if
$X$
is compact (see \cite[arXiv v1, Proposition~3.2]{KoshinoCompactOpen}).
Under the same assumptions,
$\Met(X)$
is an \emph{$F_{\sigma\delta}$ set} in
$(\CPM(X),\tco)$,
that is,
a countable intersection of countable unions of closed sets (see \cite[arXiv v1, Proposition~3.1]{KoshinoCompactOpen}).

For a subset
$A$
of a topological space
$Y$,
we denote by
$\cl_Y(A)$
the \emph{closure} of
$A$
in
$Y$.
We say that
$A$
is \emph{relatively compact} in
$Y$
if
$\cl_Y(A)$
is compact.

We take the supremum and the infimum of a nonnegative function over the empty set to be zero and
$+\infty$,
respectively.
Let
$d$
be a pseudometric on a set
$Y$.
For
$x\in Y$
and
$A\subseteq Y$,
we define the \emph{distance} from
$x$
to
$A$
and the \emph{diameter} of
$A$,
respectively,
by
\[
 d(x,A)=\inf_{y\in A}d(x,y),\qquad
 \diam_d A=\sup_{y,z\in A}d(y,z).
\]
In particular,
$d(x,\EmptySet)=+\infty$
and
$\diam_d\EmptySet=0$.

Let
$\MetricSpace{Y}{d}$
be a metric space.
For
$x\in Y$
and
$r>0$,
we denote by
$\yoopenball{x}{r}{d}=\{y\in Y\mid d(x,y)<r\}$
the \emph{open ball} of radius
$r$
centered at
$x$.
For
$A\subseteq Y$
and
$\varepsilon>0$,
a finite subset
$F$
of
$A$
is called a \emph{finite $\varepsilon$-net} of
$A$
if
$A\subseteq\bigcup_{x\in F}\yoopenball{x}{\varepsilon}{d}$.
We say that
$A$
is \emph{totally bounded} if
$A$
has a finite
$\varepsilon$-net
for every
$\varepsilon>0$.

For real-valued functions
$p,q$
on
$X^2$,
we write
$p\le q$
if
$p(x,y)\le q(x,y)$
for all
$x,y\in X$.
\begin{definition}\label{def:bounds-closure}
Let
$\metfam{K}\subseteq\CPM(X)$.
We call
$\rho\in\Met(X)$
a \emph{common upper bound} of
$\metfam{K}$
if
$p\le\rho$
for every
$p\in\metfam{K}$.
Similarly,
we call
$\lambda\in\Met(X)$
a \emph{common lower bound} of
$\metfam{K}$
if
$\lambda\le p$
for every
$p\in\metfam{K}$.

We denote by
$\tpt$
the \emph{topology of pointwise convergence} on
$\R^{X^2}$,
that is,
the product topology.
We define the \emph{pointwise closure} of
$\metfam{K}$
by
$\ptcl{\metfam{K}}=\cl_{(\R^{X^2},\tpt)}(\metfam{K})$.
\end{definition}

Consider an equicontinuous family of maps from a topological space into a metric space.
Assume that at each point the set of values has compact closure.
In the proof of the Arzelà--Ascoli theorem,
Munkres showed that on the pointwise closure of this family the topology of pointwise convergence coincides with that of uniform convergence on compact sets (see \cite[proof of Theorem~47.1(a), Step~3]{MunkresTopology}).

We regard a nonempty family
$\metfam{K}$
of continuous pseudometrics on
$X$
as a subset of
$\contfunc{X^2}{\R}$.
Using the Arzelà--Ascoli theorem in the form stated in \Cref{thm:arzela-ascoli},
we show in \Cref{prop:envelope} that
$\metfam{K}$
is relatively compact in
$(\CPM(X),\tco)$
if and only if it has a common upper bound.

Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
For each
$\tau\in\{\tuni,\tco\}$,
the family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tau)$
if and only if its closure in
$(\CPM(X),\tau)$
is compact and coincides with its closure in
$(\Met(X),\tau)$
(see \Cref{prop:pointwise-hull}).
When the closure in
$(\CPM(X),\tau)$
is compact,
the following two theorems characterize the admissibility of all its elements by a separation condition for each topology.

\subsection{Main theorems}
For the uniform topology,
we estimate the distance from each point to the complement of a neighborhood uniformly over the family.
\begin{theorem}\label{thm:uniform}
Let
$X$
be a metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{uniform:a} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tuni)$.
\item\label{uniform:b} \condname{Total boundedness and separation from complements of neighborhoods} Both of the following conditions hold.
\begin{enumerate}[leftmargin=*,label=\textup{(U\arabic*)},ref=\textup{(U\arabic*)}]
\item\label{cond:tot} The family
$\metfam{K}$
is totally bounded with respect to
$\truncdist{X}$.
\item\label{cond:sep} For every
$x\in X$
and every open neighborhood
$U\ne X$
of
$x$,
we have
$\inf\{d(x,y)\mid d\in \metfam{K},\ y\in X\setminus U\}>0$.
\end{enumerate}
\end{equivconds}
\end{theorem}

We prove \Cref{thm:uniform} in Section~\ref{subsec:proof-uniform}.

A family compact in the compact-open topology need not satisfy condition~\ref{cond:sep} (see \Cref{ex:short-edge}).
For this reason,
fix a point
$x$
and a sequence
$\{y_j\}_{j\in\indices}$
outside a neighborhood of
$x$,
allowing repetitions.
We require that there exist an integer
$N$
depending on the sequence such that for each
$d\in\metfam{K}$
we can choose an index
$0\le j\le N$
with
$d(x,y_j)\ge 2^{-j}$.
\begin{theorem}\label{thm:compact-open}
Let
$X$
be a metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{co:a} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tco)$.
\item\label{co:b} \condname{A common upper bound and separation by sequences} Both of the following conditions hold.
\begin{enumerate}[leftmargin=*,label=\textup{(K\arabic*)},ref=\textup{(K\arabic*)}]
\item\label{cond:upper} There exists
$\rho\in\Met(X)$
such that
$d\le\rho$
for every
$d\in \metfam{K}$.
\item\label{cond:finite-sep} For every
$x\in X$,
every open neighborhood
$U$
of
$x$,
and every sequence
$\{y_j\}_{j\in\indices}$
in
$X\setminus U$,
there exists
$N\in\indices$
such that for every
$d\in \metfam{K}$
we have
\begin{equation}\label{eq:finite-test}
 \max_{0\le j\le N}2^j d(x,y_j)\ge 1.
\end{equation}
\end{enumerate}
\end{equivconds}
\end{theorem}

We prove \Cref{thm:compact-open} in Section~\ref{subsec:proof-compactopen}.
Under condition~\ref{cond:upper},
condition~\ref{cond:finite-sep} is equivalent to
$\ptcl{\metfam{K}}\subseteq\Met(X)$.
Under condition~\ref{cond:tot},
the two separation conditions~\ref{cond:sep} and~\ref{cond:finite-sep} are equivalent (see \Cref{cor:separation-comparison}).
To characterize compactness in either theorem,
it suffices to add the requirement that
$\metfam{K}$
be closed in
$\Met(X)$
in the topology under consideration.

\medskip\noindent\textbf{Organization.}\enspace
In Section~\ref{sec:bounds} we study relative compactness and pointwise closures of families of continuous pseudometrics.
In Section~\ref{sec:uniform} we prove \Cref{thm:uniform} and \Cref{thm:compact-open} and compare the two separation conditions.
In Section~\ref{sec:infinity} we characterize condition~\ref{cond:tot} in terms of restrictions to finite or compact sets.
In \Cref{prop:noncompactness} we prove a decomposition formula for the Kuratowski measure of noncompactness (see \cite[p.~303]{Kuratowski1930} for the definition).
In Section~\ref{sec:compactopen} we obtain criteria for relative compactness on
$\sigma$-compact
spaces and on separable spaces.
We conclude with families of length metrics on locally compact spaces.

\medskip\noindent\textbf{Conventions and notation.}\enspace
Throughout the paper,
unless otherwise stated,
$X$
denotes a nonempty metrizable space and the families of metrics and pseudometrics under consideration are nonempty.
We index sequences by
$\indices$.

\begin{useofai}
The author used OpenAI Codex (GPT-6) to develop the criteria,
counterexamples and proofs,
to search the literature,
and to prepare the Japanese manuscript,
the English translation and the \LaTeX{} source.
\end{useofai}

\begin{acknowledgements}
The author was supported by JSPS KAKENHI Grant Number JP24KJ0182.
\end{acknowledgements}

\section{Common upper bounds and pointwise closures}\label{sec:bounds}
We first study compactness in the space of continuous pseudometrics.
We then determine when the closure of a family of admissible metrics in this space consists of admissible metrics.

\subsection{The Arzelà--Ascoli theorem and families of continuous pseudometrics}
If a family of continuous pseudometrics has a common upper bound,
then the family is pointwise bounded and the triangle inequality implies equicontinuity.
Conversely,
for a pointwise bounded equicontinuous family,
we can construct a common upper bound by using the pointwise supremum.

For
$\metfam{K}\subseteq\CPM(X)$
and
$A\subseteq X^2$,
we define the \emph{family of restrictions} of
$\metfam{K}$
to
$A$
by
$\rstr{\metfam{K}}{A}=\{\rstr{p}{A}\mid p\in\metfam{K}\}$.
Let
$C$
be a compact subset of
$X$.
For
$f,g\in\contfunc{C^2}{\R}$,
we define the \emph{uniform metric}
$\uniformdist{C}$
on
$\contfunc{C^2}{\R}$
by
\[
 \uniformdist{C}(f,g)=\supnorm{f-g}{C^2}=\sup_{x,y\in C}\abs{f(x,y)-g(x,y)}.
\]
Unless otherwise stated,
total boundedness and finite nets for
$\rstr{\metfam{K}}{C^2}$
are understood with respect to
$\uniformdist{C}$.

Let
$S$
be a topological space and let
$\MetricSpace{Y}{d}$
be a metric space.
A family
$H\subseteq\contfunc{S}{Y}$
is said to be \emph{equicontinuous} if for every
$s\in S$
and every
$\varepsilon>0$
there exists an open neighborhood
$V$
of
$s$
such that
$d(f(s),f(t))<\varepsilon$
for all
$f\in H$
and
$t\in V$.
We say that
$H$
is \emph{pointwise bounded} if the set
$\{f(s)\mid f\in H\}$
is bounded for each
$s\in S$.

Every metrizable space is a first countable Hausdorff space and hence a
$k$-space
(see \cite[Theorem~3.3.20]{EngelkingGeneralTopology}).
Since a subset of the real line is relatively compact if and only if it is bounded,
we can use the generalization of the Arzelà--Ascoli theorem by Bagley and Yang and its variant by Kelley (see \cite[Theorems~8.2.10 and~8.2.11]{EngelkingGeneralTopology}) in the following form.
\begin{theorem}[Arzelà--Ascoli]\label{thm:arzela-ascoli}
Let
$S$
be a metrizable space and equip
$\contfunc{S}{\R}$
with the compact-open topology.
Let
$H$
be a closed subset of
$\contfunc{S}{\R}$.
Then the following three conditions are equivalent.
\begin{equivconds}
\item\label{ascoli:compact} \condname{Compactness} The family
$H$
is compact.
\item\label{ascoli:global} \condname{Equicontinuity and pointwise boundedness} The family
$H$
is equicontinuous and pointwise bounded.
\item\label{ascoli:local} \condname{Equicontinuity on compact sets and pointwise boundedness} The family
$H$
is pointwise bounded and for every compact subset
$L$
of
$S$
the family
$\{\rstr{f}{L}\mid f\in H\}$
is equicontinuous.
\end{equivconds}
\end{theorem}

We apply \Cref{thm:arzela-ascoli} to the closure of a family of continuous pseudometrics.
\begin{proposition}\label{prop:envelope}
Let
$X$
be a metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\CPM(X)$.
Define the map
$\envelope{\metfam{K}}\colon X^2\to[0,+\infty]$
by
\[
 \envelope{\metfam{K}}(x,y)=\sup_{p\in\metfam{K}}p(x,y)\qquad(x,y\in X).
\]
Then the following four conditions are equivalent.
\begin{enumerate}[label=\textup{(E\arabic*)},ref=\textup{(E\arabic*)}]
\item\label{env:compact} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\CPM(X),\tco)$.
\item\label{env:local} \condname{Total boundedness of the restrictions} For every compact subset
$C$
of
$X$,
the family
$\rstr{\metfam{K}}{C^2}$
is totally bounded.
\item\label{env:sup} \condname{Continuity of the pointwise supremum} The function
$\envelope{\metfam{K}}$
takes only finite values and belongs to
$\CPM(X)$.
\item\label{env:upper} \condname{Existence of a common upper bound} The family
$\metfam{K}$
has a common upper bound.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of \Cref{prop:envelope}]
Put
$\metfam{H}=\cl_{(\CPM(X),\tco)}(\metfam{K})$.
For each choice of points,
nonnegativity,
symmetry,
vanishing on the diagonal and the triangle inequality are closed conditions on finitely many values.
Since the point evaluations are continuous,
$\CPM(X)$
is closed in
$\contfunc{X^2}{\R}$.
Thus
$\metfam{H}$
is also closed in this function space.

For every compact subset
$C$
of
$X$,
the restriction map
\[
 R_C\colon(\CPM(X),\tco)\to\MetricSpace{\contfunc{C^2}{\R}}{\uniformdist{C}},
 \qquad R_C(p)=\rstr{p}{C^2}
\]
is continuous.
If condition~\ref{env:compact} holds,
then
$R_C(\metfam{H})$
is compact.
Hence its subset
$R_C(\metfam{K})$
is totally bounded.
This proves condition~\ref{env:local}.

Conversely,
assume condition~\ref{env:local}.
For every compact subset
$C$
of
$X$,
the continuity of
$R_C$
implies that
\[
 R_C(\metfam{H})\subseteq\cl_{\contfunc{C^2}{\R}}\bigl(R_C(\metfam{K})\bigr).
\]
The closure on the right is compact since it is the closure of a totally bounded subset of a complete metric space.
Since
$C^2$
is compact,
$\uniformdist{C}$
induces the compact-open topology.
Applying \Cref{thm:arzela-ascoli} to this closure,
we see that its subfamily
$R_C(\metfam{H})$
is equicontinuous and pointwise bounded.

Let
$L$
be a compact subset of
$X^2$.
For the coordinate projections
$\pi_1,\pi_2$,
put
$C=\pi_1(L)\cup\pi_2(L)$.
Then
$C$
is compact and
$L\subseteq C^2$.
Restricting the functions in
$R_C(\metfam{H})$
to
$L$,
we see that
$\rstr{\metfam{H}}{L}=\{\rstr{f}{L}\mid f\in R_C(\metfam{H})\}$
is equicontinuous and pointwise bounded.
Taking singletons for
$L$,
we see that
$\metfam{H}$
is pointwise bounded.
Applying the implication from \ref{ascoli:local} to \ref{ascoli:compact} in \Cref{thm:arzela-ascoli} with
$S=X^2$,
we obtain condition~\ref{env:compact}.

Assume condition~\ref{env:compact}.
By \Cref{thm:arzela-ascoli},
the subfamily
$\metfam{K}$
of
$\metfam{H}$
is pointwise bounded and equicontinuous.
Thus
$\envelope{\metfam{K}}$
takes only finite values.
For all
$u,v\in X^2$,
we have
\[
 \abs{\envelope{\metfam{K}}(u)-\envelope{\metfam{K}}(v)}
 \le\sup_{p\in\metfam{K}}\abs{p(u)-p(v)}.
\]
By equicontinuity,
$\envelope{\metfam{K}}$
is continuous.
For all
$x,y,z\in X$,
the triangle inequality for each
$p\in\metfam{K}$
implies that
\[
 \envelope{\metfam{K}}(x,z)
 \le\sup_{p\in\metfam{K}}\bigl(p(x,y)+p(y,z)\bigr)
 \le\envelope{\metfam{K}}(x,y)+\envelope{\metfam{K}}(y,z).
\]
The pointwise supremum is symmetric and vanishes on the diagonal.
Thus condition~\ref{env:sup} holds.

Assume condition~\ref{env:sup}.
Take
$d_0\in\Met(X)$
and put
$\rho=d_0+\envelope{\metfam{K}}$.
Since
$\rho$
is a continuous metric,
every open ball in
$\MetricSpace{X}{\rho}$
is open in the original topology.
Conversely,
since
$d_0\le\rho$,
for every
$x\in X$
and
$r>0$
we have
$\yoopenball{x}{r}{\rho}\subseteq\yoopenball{x}{r}{d_0}$.
Hence
$\rho\in\Met(X)$
and we obtain condition~\ref{env:upper}.

Finally,
assume condition~\ref{env:upper} and let
$\rho$
be a common upper bound.
By continuity of the point evaluations,
$0\le p\le\rho$
for every
$p\in\metfam{H}$.
For every such
$p$
and all
$x,y,z,w\in X$,
the triangle inequality implies that
\begin{equation}\label{eq:two-pairs}
 \abs{p(x,y)-p(z,w)}\le p(x,z)+p(y,w)\le\rho(x,z)+\rho(y,w).
\end{equation}
For each
$(x,y)\in X^2$
and
$\varepsilon>0$,
the set of all
$(z,w)$
satisfying
$\rho(x,z)+\rho(y,w)<\varepsilon$
is an open neighborhood of
$(x,y)$.
Hence
$\metfam{H}$
is equicontinuous.
The bound
$0\le p\le\rho$
for all
$p\in\metfam{H}$
also implies pointwise boundedness.
Applying \Cref{thm:arzela-ascoli} to the closed subset
$\metfam{H}$
of
$\contfunc{X^2}{\R}$,
we obtain condition~\ref{env:compact}.
\end{proof}

For a family of admissible metrics,
the pointwise supremum itself can serve as a common upper bound whenever it is a continuous pseudometric.
\begin{corollary}\label{cor:metric-envelope}
Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If
$\envelope{\metfam{K}}\in\CPM(X)$,
then
$\envelope{\metfam{K}}\in\Met(X)$.
\end{corollary}
\begin{proof}[Proof of \Cref{cor:metric-envelope}]
Take
$d_*\in\metfam{K}$.
Since
$d_*\le\envelope{\metfam{K}}$,
the pseudometric
$\envelope{\metfam{K}}$
separates distinct points.
For every
$x\in X$
and every
$r>0$,
we have
\[
 \yoopenball{x}{r}{\envelope{\metfam{K}}}\subseteq\yoopenball{x}{r}{d_*}.
\]
By continuity of
$\envelope{\metfam{K}}$,
the ball on the left is open in the original topology.
Since
$d_*$
is admissible,
the inclusion shows that
$\envelope{\metfam{K}}$
induces the original topology.
\end{proof}

In the next lemma we use a single admissible metric
$\rho_0$
to measure how close two points of a compact set are.
We do not require
$\rho_0$
to belong to
$\metfam{K}$
or to be a common upper bound of
$\metfam{K}$.
\begin{lemma}\label{lem:diagonal}
Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$
and let
$C$
be a nonempty compact subset of
$X$.
Fix any
$\rho_0\in\Met(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{diag:a} \condname{Total boundedness of the restrictions} The family
$\rstr{\metfam{K}}{C^2}$
is totally bounded.
\item\label{diag:b} \condname{Bounded diameters and a uniform estimate at the diagonal} Both of the following conditions hold.
\begin{enumerate}[leftmargin=*,label=\textup{(D\arabic*)},ref=\textup{(D\arabic*)}]
\item\label{diag:diameter} We have
$\sup_{d\in\metfam{K}}\diam_d C<\infty$.
\item\label{diag:limit} We have
$\displaystyle \lim_{t\to 0^+}\sup_{\substack{d\in\metfam{K},\ x,y\in C\\ \rho_0(x,y)\le t}}d(x,y)=0$.
\end{enumerate}
\end{equivconds}
\end{lemma}
\begin{proof}[Proof of \Cref{lem:diagonal}]
Put
$s=\rstr{\envelope{\metfam{K}}}{C^2}$.
For every compact subset
$B$
of
$C$
and all
$f,g\in\rstr{\metfam{K}}{C^2}$,
we have
$\uniformdist{B}(\rstr{f}{B^2},\rstr{g}{B^2})\le\uniformdist{C}(f,g)$.
Thus total boundedness on
$C^2$
implies total boundedness on every such
$B^2$.
For the converse take
$B=C$.
Applying the equivalence of \ref{env:local} and \ref{env:sup} in \Cref{prop:envelope} to
$\rstr{\metfam{K}}{C^2}$
on
$C$,
we see that condition~\ref{diag:a} is equivalent to
$s\in\CPM(C)$.

Assume that
$s\in\CPM(C)$.
Since
$s$
is bounded on the compact set
$C^2$,
we have
$\sup_{d\in\metfam{K}}\diam_d C=\max_{x,y\in C}s(x,y)<\infty$.
Since
$\rstr{\metfam{K}}{C^2}\subseteq\Met(C)$,
applying \Cref{cor:metric-envelope} to this family yields
$s\in\Met(C)$.
The identity map
$\MetricSpace{C}{\rstr{\rho_0}{C^2}}\to\MetricSpace{C}{s}$
is continuous on a compact metric space and hence uniformly continuous.
Thus
\[
 \lim_{t\to 0^+} \sup_{\substack{x,y\in C\\ \rho_0(x,y)\le t}} s(x,y)=0.
\]
Since
$s(x,y)=\sup_{d\in\metfam{K}}d(x,y)$
for all
$x,y\in C$,
we obtain condition~\ref{diag:limit}.

Conversely,
assume condition~\ref{diag:b}.
By condition~\ref{diag:diameter},
the pointwise supremum
$s$
is finite and hence is a pseudometric.
Thus for all
$x,y,z,w\in C$,
we have
\[
 \abs{s(x,y)-s(z,w)}\le s(x,z)+s(y,w).
\]
By condition~\ref{diag:limit},
the sum on the right tends to zero as both
$\rho_0(x,z)$
and
$\rho_0(y,w)$
tend to zero.
Thus
$s$
is continuous and condition~\ref{diag:a} holds.
\end{proof}

\subsection{Pointwise closures and admissibility}
Under a common upper bound,
the pointwise closure in \Cref{def:bounds-closure} coincides with the closure in the compact-open topology.
\begin{lemma}\label{lem:dominated-closure}
Let
$\metfam{K}$
be a nonempty subset of
$\CPM(X)$.
If
$\metfam{K}$
has a common upper bound,
then
\[
 \ptcl{\metfam{K}}=\cl_{(\CPM(X),\tco)}(\metfam{K}).
\]
\end{lemma}
\begin{proof}[Proof of \Cref{lem:dominated-closure}]
Put
$\metfam{H}=\cl_{(\CPM(X),\tco)}(\metfam{K})$.
By \Cref{prop:envelope},
$\metfam{H}$
is compact.
Since each point evaluation is continuous,
the inclusion map
$\iota\colon(\metfam{H},\tco)\to(\R^{X^2},\tpt)$
is continuous.
Thus
$\iota$
is a continuous injection from a compact space into a Hausdorff space,
and so it is a homeomorphism onto its closed image.
Hence
$\tpt$
and
$\tco$
coincide on
$\metfam{H}$.
Since
$\metfam{K}$
is dense in
$\metfam{H}$
and
$\iota(\metfam{H})$
is closed,
we obtain
\[
 \iota(\metfam{H})=\cl_{(\R^{X^2},\tpt)}\bigl(\iota(\metfam{K})\bigr)=\ptcl{\metfam{K}}.\qedhere
\]
\end{proof}

To decide whether a continuous pseudometric is an admissible metric,
we consider the distance from each point to the complement of a neighborhood.
\begin{lemma}\label{lem:compatible}
Let
$p\in\CPM(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{admissible:a} \condname{Admissibility} We have
$p\in\Met(X)$.
\item\label{admissible:b} \condname{Separation from complements of neighborhoods} For each
$x\in X$
and each open neighborhood
$U\ne X$
of
$x$,
we have
$p(x,X\setminus U)>0$.
\end{equivconds}
\end{lemma}
\begin{proof}[Proof of \Cref{lem:compatible}]
Take
$x\in X$
and an open neighborhood
$U\ne X$
of
$x$.
Under condition~\ref{admissible:a},
there exists
$r>0$
such that
$\yoopenball{x}{r}{p}\subseteq U$.
Hence
$p(x,X\setminus U)\ge r$.

Conversely,
assume condition~\ref{admissible:b}.
For distinct points
$x,y\in X$,
the set
$X\setminus\{y\}$
is an open neighborhood of
$x$,
and hence
$p(x,y)>0$.
Thus
$p$
is a metric.
For any
$x\in X$
and any open neighborhood
$U\ne X$
of
$x$,
put
$r=p(x,X\setminus U)>0$.
Then
$\yoopenball{x}{r}{p}\subseteq U$,
so every open set in the original topology is open in
$\MetricSpace{X}{p}$.
Conversely,
by continuity of
$p$,
every open ball in
$\MetricSpace{X}{p}$
is open in the original topology.
Thus the two topologies coincide.
\end{proof}

The following proposition allows us to consider compactness of the closure and admissibility of its elements separately in the proofs of the two main theorems.
\begin{proposition}\label{prop:pointwise-hull}
Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$
and let
$\tau$
be either
$\tuni$
or
$\tco$.
Put
$\metfam{H}_{\tau}=\cl_{(\CPM(X),\tau)}(\metfam{K})$
and
$\metfam{L}_{\tau}=\cl_{(\Met(X),\tau)}(\metfam{K})$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{hull:compact} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tau)$.
\item\label{hull:admissible} \condname{Compactness and equality of the closures} The family
$\metfam{H}_{\tau}$
is compact and
$\metfam{H}_{\tau}=\metfam{L}_{\tau}$.
\end{equivconds}
\end{proposition}
\begin{proof}[Proof of \Cref{prop:pointwise-hull}]
By the formula for closure in a subspace,
we have
\begin{equation}\label{eq:relative-closure}
 \metfam{L}_{\tau}=\metfam{H}_{\tau}\cap\Met(X).
\end{equation}
Thus
$\metfam{H}_{\tau}=\metfam{L}_{\tau}$
if and only if
$\metfam{H}_{\tau}\subseteq\Met(X)$.

Assume condition~\ref{hull:compact}.
Then
$\metfam{L}_{\tau}$
is a compact subset of the Hausdorff space
$(\CPM(X),\tau)$
and hence is closed there.
Since
$\metfam{K}\subseteq\metfam{L}_{\tau}$,
we have
$\metfam{H}_{\tau}\subseteq\metfam{L}_{\tau}$.
By \eqref{eq:relative-closure},
$\metfam{H}_{\tau}=\metfam{L}_{\tau}$.
This proves condition~\ref{hull:admissible}.
Conversely,
under condition~\ref{hull:admissible},
$\metfam{L}_{\tau}$
is compact.
Thus condition~\ref{hull:compact} holds.
\end{proof}

\section{Proofs of the main theorems and separation conditions}\label{sec:uniform}
By \Cref{prop:pointwise-hull},
it remains to determine which separation condition ensures admissibility of every element of the compact closure.
The argument depends on the topology in which we take the closure.

\subsection{Proof of Theorem~\ref*{thm:uniform} (uniform topology)}\label{subsec:proof-uniform}
To apply \Cref{prop:pointwise-hull} to the uniform topology,
we first verify completeness with respect to the metric
$\truncdist{X}$
defined in \eqref{eq:uniform}.
\begin{lemma}\label{lem:complete}
Let
$X$
be a metrizable space.
Then the metric space
$\MetricSpace{\CPM(X)}{\truncdist{X}}$
is complete.
\end{lemma}
\begin{proof}[Proof of \Cref{lem:complete}]
The space
$\CPM(X)$
is complete with respect to the extended metric
$\yometdis{X}$
(see \cite[arXiv v3, Lemma~2.4]{IshikiBaire}).
For
$p,q\in\CPM(X)$
and
$0<\varepsilon<1$,
it follows from \eqref{eq:uniform} that
$\truncdist{X}(p,q)<\varepsilon$
if and only if
$\yometdis{X}(p,q)<\varepsilon$.
Thus every Cauchy sequence with respect to
$\truncdist{X}$
is Cauchy with respect to
$\yometdis{X}$
and converges to some
$p\in\CPM(X)$
with respect to
$\yometdis{X}$.
Since
$\truncdist{X}\le\yometdis{X}$,
the sequence also converges to
$p$
with respect to
$\truncdist{X}$.
\end{proof}

\begin{proof}[Proof of \Cref{thm:uniform}]
Put
$\metfam{H}_{\tuni}=\cl_{(\CPM(X),\tuni)}(\metfam{K})$.
By \Cref{lem:complete},
compactness of
$\metfam{H}_{\tuni}$
is equivalent to condition~\ref{cond:tot}.
Indeed,
in a complete metric space the closure of a totally bounded set is complete and totally bounded,
and hence compact.
Conversely,
every subset of a compact metric space is totally bounded.

Assume condition~\ref{cond:tot}.
Fix
$x\in X$
and an open neighborhood
$U\ne X$
of
$x$,
and put
$A=X\setminus U$.
Take
$p,q\in\CPM(X)$
with
$\truncdist{X}(p,q)<1$.
Taking the infimum over
$y\in A$
on both sides of
$p(x,y)\le q(x,y)+\truncdist{X}(p,q)$
and interchanging
$p$
and
$q$,
we obtain
\[
 \abs{p(x,A)-q(x,A)}\le\truncdist{X}(p,q).
\]
Hence the map
$p\mapsto p(x,A)$
is continuous in the uniform topology.
Since
$\metfam{K}$
is dense in the compact space
$\metfam{H}_{\tuni}$,
we have
\[
 \inf_{d\in\metfam{K},\,y\in A}d(x,y)
 =\inf_{d\in\metfam{K}}d(x,A)
 =\min_{p\in\metfam{H}_{\tuni}}p(x,A).
\]
By \Cref{lem:compatible},
condition~\ref{cond:sep} is therefore equivalent to
$\metfam{H}_{\tuni}\subseteq\Met(X)$.
By \eqref{eq:relative-closure},
this inclusion is equivalent to equality of the two closures.
Applying \Cref{prop:pointwise-hull} with
$\tau=\tuni$,
we obtain the theorem.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:compact-open} (compact-open topology)}\label{subsec:proof-compactopen}
For a family
$\metfam{K}\subseteq\Met(X)$
with a common upper bound,
we use the separation condition on sequences to decide whether
$\ptcl{\metfam{K}}\subseteq\Met(X)$.
\begin{proof}[Proof of \Cref{thm:compact-open}]
Put
$\metfam{H}=\cl_{(\CPM(X),\tco)}(\metfam{K})$.
By \Cref{prop:envelope},
compactness of
$\metfam{H}$
is equivalent to condition~\ref{cond:upper}.
Thus by \Cref{prop:pointwise-hull} and \eqref{eq:relative-closure},
it suffices to show that under condition~\ref{cond:upper} the inclusion
$\metfam{H}\subseteq\Met(X)$
is equivalent to condition~\ref{cond:finite-sep}.
Assume condition~\ref{cond:upper}.
Then
$\metfam{H}=\ptcl{\metfam{K}}$
by \Cref{lem:dominated-closure}.

First assume that
$\metfam{H}\subseteq\Met(X)$.
Fix
$x\in X$,
an open neighborhood
$U$
of
$x$,
and a sequence
$\{y_j\}_{j\in\indices}$
in
$X\setminus U$.
Fix
$p\in\metfam{H}$.
By \Cref{lem:compatible},
$p(x,X\setminus U)>0$.
For this
$p$,
we have
$p(x,y_j)\ge p(x,X\setminus U)>2^{-j}$
for all sufficiently large
$j$.
For each
$j\in\indices$,
put
\[
 \metfam{O}_j=\{p\in\metfam{H}\mid 2^jp(x,y_j)>1\}.
\]
By continuity of the point evaluations,
$\{\metfam{O}_j\}_{j\in\indices}$
is an open cover of
$\metfam{H}$.
Let
$N$
be the largest index in a finite subcover.
Then
\[
 \metfam{K}\subseteq\metfam{H}=\bigcup_{j=0}^N\metfam{O}_j.
\]
This
$N$
is independent of
$d\in\metfam{K}$,
and for each
$d$
we can take
$0\le j\le N$
such that
$2^jd(x,y_j)>1$.
Thus condition~\ref{cond:finite-sep} holds.

Conversely,
assume condition~\ref{cond:finite-sep}.
For any
$x,U,\{y_j\}_{j\in\indices}$
as in this condition,
take
$N$
satisfying \eqref{eq:finite-test}.
The map
\[
 (\R^{X^2},\tpt)\to\R,\qquad
 p\mapsto\max_{0\le j\le N}2^jp(x,y_j)
\]
is continuous since it is the maximum of finitely many continuous functions.
The inverse image of
$[1,\infty)$
is therefore a closed set containing
$\metfam{K}$.
Hence it contains
$\ptcl{\metfam{K}}=\metfam{H}$.
Namely,
for the same
$N$
and every
$p\in\metfam{H}$,
we have
\begin{equation}\label{eq:hull-finite-test}
 \max_{0\le j\le N}2^jp(x,y_j)\ge1.
\end{equation}

We show that
$\metfam{H}\subseteq\Met(X)$.
For the sake of contradiction,
suppose that some
$p\in\metfam{H}$
is not an admissible metric.
By \Cref{lem:compatible},
there exist
$x\in X$
and an open neighborhood
$U\ne X$
of
$x$
such that
$p(x,X\setminus U)=0$.
For each
$j\in\indices$,
take
$y_j\notin U$
such that
$p(x,y_j)<2^{-j}$.
For this sequence we have
$\max_{0\le j\le N}2^jp(x,y_j)<1$
for every
$N$,
contrary to \eqref{eq:hull-finite-test}.
\end{proof}

\subsection{Separation of points and complements of neighborhoods}
On a compact space,
to verify that a continuous pseudometric is an admissible metric,
it suffices to show that it separates distinct points.
\begin{corollary}\label{cor:compact-base}
Let
$X$
be a compact metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{base:a} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tuni)$.
\item\label{base:b} \condname{A common upper bound and separation of points} The family
$\metfam{K}$
has a common upper bound and
$\inf_{d\in\metfam{K}}d(x,y)>0$
for any two distinct points
$x,y\in X$.
\end{equivconds}
\end{corollary}
\begin{proof}[Proof of \Cref{cor:compact-base}]
Since
$X$
is compact,
we have
$\tuni=\tco$.
By \Cref{prop:envelope},
$\metfam{H}=\cl_{(\CPM(X),\tco)}(\metfam{K})$
is compact if and only if
$\metfam{K}$
has a common upper bound.
If
$\metfam{H}$
is compact,
then by continuity of the point evaluations and density of
$\metfam{K}$
in
$\metfam{H}$,
for all
$x,y\in X$
we have
\[
 \inf_{d\in\metfam{K}}d(x,y)=\min_{p\in\metfam{H}}p(x,y).
\]
If
$p\in\metfam{H}$
separates distinct points,
then the identity map
$X\to\MetricSpace{X}{p}$
is a continuous bijection from a compact space onto a Hausdorff space and hence a homeomorphism.
Thus condition~\ref{base:b} is equivalent to compactness of
$\metfam{H}$
together with
$\metfam{H}\subseteq\Met(X)$.
The result follows from \eqref{eq:relative-closure} and \Cref{prop:pointwise-hull}.
\end{proof}

Even on a compact space,
the lower bound for each pair of distinct points cannot be omitted.
\begin{example}\label{ex:collapse}
Let
$X$
be a compact metrizable space with at least two points and take
$\rho\in\Met(X)$.
Then
$\metfam{K}=\{2^{-n}\rho\mid n\in\indices\}$
is closed in
$(\Met(X),\tuni)$
and totally bounded with respect to
$\truncdist{X}$.
The family
$\metfam{K}$
has a common upper bound
$\rho$,
but it is not relatively compact in
$(\Met(X),\tuni)$.
\end{example}
\begin{proof}[Proof of \Cref{ex:collapse}]
Denote by
$0$
the zero pseudometric on
$X$.
Since
$\yometdis{X}(2^{-n}\rho,0)=2^{-n}\diam_\rho X\to0$,
the family
$\metfam{K}\cup\{0\}$
is compact in the uniform topology and closed in
$\CPM(X)$.
Since
$X$
has at least two points,
$(\metfam{K}\cup\{0\})\cap\Met(X)=\metfam{K}$.
Hence
$\metfam{K}$
is closed in
$\Met(X)$
and totally bounded with respect to
$\truncdist{X}$.
Although
$\rho$
is a common upper bound of
$\metfam{K}$,
for every
$x\ne y$
we have
$\inf_{n\in\indices}2^{-n}\rho(x,y)=0$.
By \Cref{cor:compact-base},
$\metfam{K}$
is not relatively compact.
\end{proof}

We next compare the separation conditions~\ref{cond:sep} and~\ref{cond:finite-sep} of the two main theorems for an arbitrary metrizable space
$X$.
\begin{lemma}\label{lem:uniform-to-finite}
Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If condition~\ref{cond:sep} holds,
then condition~\ref{cond:finite-sep} holds.
\end{lemma}
\begin{proof}[Proof of \Cref{lem:uniform-to-finite}]
Assume condition~\ref{cond:sep} and take
$x,U,\{y_j\}_{j\in\indices}$
as in condition~\ref{cond:finite-sep}.
Choose
$N\in\indices$
such that
$2^{-N}\le\inf_{d\in\metfam{K}}d(x,X\setminus U)$.
Then
$2^Nd(x,y_N)\ge1$
for every
$d\in\metfam{K}$.
Thus \eqref{eq:finite-test} holds.
\end{proof}

Under total boundedness we also have the converse.
\begin{corollary}\label{cor:separation-comparison}
Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If condition~\ref{cond:tot} holds,
then conditions~\ref{cond:sep} and~\ref{cond:finite-sep} are equivalent.
\end{corollary}
\begin{proof}[Proof of \Cref{cor:separation-comparison}]
By \Cref{lem:uniform-to-finite},
it suffices to deduce condition~\ref{cond:sep} from condition~\ref{cond:finite-sep}.
Assume condition~\ref{cond:finite-sep}.
By condition~\ref{cond:tot} and \Cref{lem:complete},
$\metfam{H}_{\tuni}=\cl_{(\CPM(X),\tuni)}(\metfam{K})$
is compact.
Since
$\tco\subseteq\tuni$,
the family
$\metfam{H}_{\tuni}$
is also compact and hence closed in
$(\CPM(X),\tco)$.
Moreover,
$\metfam{K}$
is dense in
$\metfam{H}_{\tuni}$
in this topology.
Thus
\[
 \metfam{H}_{\tuni}=\cl_{(\CPM(X),\tco)}(\metfam{K}).
\]
By \Cref{prop:envelope},
condition~\ref{cond:upper} holds.
Thus by \Cref{thm:compact-open},
$\metfam{K}$
is relatively compact in
$(\Met(X),\tco)$.
It follows from \Cref{prop:pointwise-hull} that
$\metfam{H}_{\tuni}\subseteq\Met(X)$.
By \eqref{eq:relative-closure},
$\cl_{(\Met(X),\tuni)}(\metfam{K})=\metfam{H}_{\tuni}$
is compact.
Now \Cref{thm:uniform} implies condition~\ref{cond:sep}.
\end{proof}

In the next two examples,
$X$
is a countably infinite discrete space.
In \Cref{ex:short-edge} we show that without condition~\ref{cond:tot},
condition~\ref{cond:finite-sep} need not imply condition~\ref{cond:sep}.
In \Cref{ex:weaker} we show that even under condition~\ref{cond:tot},
the inequalities
$\inf_{d\in\metfam{K}}d(x,y)>0$
for all distinct
$x,y\in X$
need not imply condition~\ref{cond:finite-sep}.

\begin{example}\label{ex:short-edge}
Let
$\discrete$
be the discrete metric on the discrete space
$X=\indices$.
For each
$n\in\indices$,
let
$d_n$
be the metric obtained from
$\discrete$
by decreasing only the distance between
$0$
and
$n+1$
to
$2^{-(n+1)}$.
Then the family
$\metfam{K}=\{\discrete\}\cup\{d_n\mid n\in\indices\}$
is compact in
$\tco$
and satisfies condition~\ref{cond:finite-sep}.
However,
$\metfam{K}$
fails to satisfy condition~\ref{cond:sep} and has no common lower bound.
Moreover,
$\metfam{K}$
is not totally bounded with respect to
$\truncdist{X}$.
\end{example}
\begin{proof}[Proof of \Cref{ex:short-edge}]
Among the three distances determined by three distinct points,
at least two are equal to
$1$
and the remaining distance is at most
$1$.
Thus the triangle inequality holds.
Since the distance between distinct points with respect to
$d_n$
is at least
$2^{-(n+1)}$,
the metric
$d_n$
induces the discrete topology.

Fix a compact subset
$C$
of
$X$.
Since
$C$
is finite,
for all sufficiently large
$n$
we have
$n+1\notin C$
and
$\rstr{d_n}{C^2}=\rstr{\discrete}{C^2}$.
Thus
$d_n\to\discrete$
in
$\tco$,
so the family
$\metfam{K}$
consisting of this sequence and its limit is compact.
By \Cref{thm:compact-open},
condition~\ref{cond:finite-sep} holds.

Take
$x=0$
and
$U=\{0\}$.
Since
$n+1\notin U$
and
$d_n(0,n+1)=2^{-(n+1)}\to0$,
condition~\ref{cond:sep} fails.
For the sake of contradiction,
suppose that
$\metfam{K}$
has a common lower bound
$\lambda$.
Since
$\lambda(0,n+1)\le2^{-(n+1)}$,
the sequence
$\{n+1\}_{n\in\indices}$
converges to
$0$
with respect to
$\lambda$.
This contradicts the fact that
$0$
is isolated.

For
$m\ne n$,
comparison at
$(0,n+1)$
yields
$\truncdist{X}(d_m,d_n)\ge1-2^{-(n+1)}\ge1/2$.
Thus every open ball of radius
$1/4$
in
$\MetricSpace{\Met(X)}{\truncdist{X}}$
contains at most one term of
$\{d_n\}_{n\in\indices}$,
so
$\metfam{K}$
is not totally bounded.
\end{proof}

\begin{example}\label{ex:weaker}
Let
$\discrete$
be the discrete metric on the discrete space
$X=\indices$.
Define the map
$f\colon X\to\R$
by
$f(0)=0$
and
$f(n+1)=2^{-n}$
for
$n\in\indices$.
For
$x,y\in X$,
put
$p(x,y)=\abs{f(x)-f(y)}$.
For
$n\in\indices$,
put
$e_n=p+2^{-n}\discrete$.
Then the family
$\metfam{K}=\{e_n\mid n\in\indices\}$
is totally bounded with respect to
$\truncdist{X}$
and closed in both
$(\Met(X),\tuni)$
and
$(\Met(X),\tco)$.
For every
$x\ne y$
we have
$\inf_{d\in \metfam{K}}d(x,y)>0$,
but
$\metfam{K}$
is relatively compact in neither topology and fails to satisfy condition~\ref{cond:finite-sep}.
\end{example}
\begin{proof}[Proof of \Cref{ex:weaker}]
Since
$f$
is injective,
$p$
is a metric.
The inequality
$e_n\ge 2^{-n}\discrete$
implies that
$e_n$
induces the discrete topology.
Moreover,
$\yometdis{X}(e_n,p)=2^{-n}$
and for every
$x\ne y$
we have
$\inf_{n\in\indices}e_n(x,y)=p(x,y)>0$.
However,
$p(0,n+1)=2^{-n}\to0$,
and hence
$p\notin\Met(X)$.

Since
$X$
is discrete,
$p\in\CPM(X)$.
Since
$e_n$
converges uniformly to
$p$,
the family
$\metfam{K}\cup\{p\}$
is compact in the uniform topology.
In particular,
$\metfam{K}$
is totally bounded with respect to
$\truncdist{X}$.

Let
$\tau\in\{\tuni,\tco\}$.
Since
$\tau\subseteq\tuni$,
the sequence
$e_n$
converges to
$p$
also in
$\tau$,
and
$\metfam{K}\cup\{p\}$
is closed as a compact subset of the Hausdorff space
$(\CPM(X),\tau)$.
Thus
\[
 \cl_{(\CPM(X),\tau)}(\metfam{K})=\metfam{K}\cup\{p\}.
\]
Since
$p\notin\metfam{K}$,
the family
$\metfam{K}$
is not closed in
$(\CPM(X),\tau)$
and hence is not compact.
On the other hand,
since
$p\notin\Met(X)$,
we have
\[
 \cl_{(\Met(X),\tau)}(\metfam{K})
 =(\metfam{K}\cup\{p\})\cap\Met(X)=\metfam{K}.
\]
Thus
$\metfam{K}$
is closed in
$(\Met(X),\tau)$
but is not relatively compact there.

We verify directly that condition~\ref{cond:finite-sep} fails.
Put
$x=0$,
$U=\{0\}$
and
$y_j=j+3$
for
$j\in\indices$.
For any
$N\in\indices$,
take
$d=e_{N+1}$.
Then for all
$0\le j\le N$
we have
\[
 e_{N+1}(0,y_j)=2^{-(j+2)}+2^{-(N+1)}
 \le \tfrac34\,2^{-j}<2^{-j}.
\]
Thus
$\max_{0\le j\le N}2^j d(0,y_j)\le3/4$,
so no
$N$
satisfies \eqref{eq:finite-test} for all
$d\in \metfam{K}$.
\end{proof}

\section{Criteria for total boundedness}\label{sec:infinity}
To apply \Cref{thm:uniform},
we need to decide when a family of admissible metrics satisfies condition~\ref{cond:tot}.
We first approximate the distance between two metrics by using their values on compact sets.

\subsection{Restrictions to compact sets and finite distance matrices}
For
$d,e\in\Met(X)$,
we study how closely the values of
$d$
and
$e$
on one compact set determine
$\truncdist{X}(d,e)$.
\begin{definition}\label{def:increasing-cover}
A sequence
$\{C_j\}_{j\in\indices}$
of nonempty compact subsets of
$X$
is called an \emph{increasing compact cover} of
$X$
if
\[
 C_j\subseteq C_{j+1}\quad(j\in\indices),\qquad
 X=\bigcup_{j\in\indices}C_j.
\]
\end{definition}

Let
$\{C_n\}_{n\in\indices}$
be an increasing compact cover of
$X$
and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Even if each
$\rstr{\metfam{K}}{C_n^2}$
is finite,
for every
$n$
it may be possible to choose
$d,e\in\metfam{K}$
that agree on
$C_n^2$
and satisfy
$\abs{d(x,y)-e(x,y)}=1$
at some pair
$(x,y)\notin C_n^2$
(see \Cref{ex:mixed}).

Krukowski proved an Arzelà--Ascoli theorem for uniform convergence of maps from a locally compact space into a metric space.
For each prescribed accuracy he requires a compact set and a tolerance such that two maps within that tolerance on the compact set are within the prescribed accuracy on the whole domain (see \cite[arXiv v1, Section~3, equation~(7) and Theorem~4]{KrukowskiAscoli}).
Here we compare the difference on
$C_n^2$
with the difference on the whole of
$X^2$.

Let
$A\subseteq X^2$.
To measure the difference between two continuous pseudometrics
$d,e\in\CPM(X)$
using only pairs in
$A$,
we define a pseudometric
$\pairdist{A}$
on
$\CPM(X)$
by
\[
 \pairdist{A}(d,e)=\sup_{(x,y)\in A}\min\{1,\abs{d(x,y)-e(x,y)}\}.
\]
Then
$\pairdist{A}(d,e)=0$
if and only if
$\rstr{d}{A}=\rstr{e}{A}$.
In particular,
$\pairdist{\EmptySet}(d,e)=0$
and
$\pairdist{X^2}(d,e)=\truncdist{X}(d,e)$.

For each
$n\in\indices$,
put
$T_n=X^2\setminus C_n^2$,
$a_n=\pairdist{C_n^2}$
and
$b_n=\pairdist{T_n}$.
Thus
$T_n$
consists of the pairs with at least one point outside
$C_n$.
For
$s\in\R$,
write
$s_+=\max\{s,0\}$.

In the following theorem we consider how much the difference on
$T_n$
exceeds that on
$C_n^2$.
In \Cref{ex:real-tail},
for every
$n$
we have
$\sup_{d,e\in\metfam{K}}b_n(d,e)=1$,
yet
$b_n(d,e)=a_n(d,e)$
for all
$d,e\in\metfam{K}$.
We can check total boundedness of the restrictions by conditions~\ref{diag:diameter} and~\ref{diag:limit} of \Cref{lem:diagonal}.

\begin{theorem}\label{thm:exhaustion}
Let
$X$
be a metrizable space,
let
$\{C_n\}_{n\in\indices}$
be an increasing compact cover of
$X$,
and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{exhaust:a} \condname{Total boundedness on the whole space} The family
$\metfam{K}$
is totally bounded with respect to
$\truncdist{X}$.
\item\label{exhaust:b} \condname{Total boundedness of the restrictions and uniform approximation} For each
$n\in\indices$
the family
$\rstr{\metfam{K}}{C_n^2}$
is totally bounded,
and
\begin{equation}\label{eq:tail-defect}
 \lim_{n\to\infty}\sup_{d,e\in\metfam{K}}\bigl(b_n(d,e)-a_n(d,e)\bigr)_+=0.
\end{equation}
\end{equivconds}
\end{theorem}
\begin{proof}[Proof of \Cref{thm:exhaustion}]
Since
$X^2=C_n^2\cup T_n$,
for all
$p,q\in\CPM(X)$
we have
$\truncdist{X}(p,q)=\max\{a_n(p,q),b_n(p,q)\}$.
Consequently,
\begin{equation}\label{eq:inside-limit}
 \bigl(b_n(p,q)-a_n(p,q)\bigr)_+
 =\truncdist{X}(p,q)-a_n(p,q).
\end{equation}
Thus \eqref{eq:tail-defect} is equivalent to uniform convergence of
$a_n$
to
$\truncdist{X}$
on
$\metfam{K}^2$.

Assume condition~\ref{exhaust:a}.
By \Cref{lem:complete},
the family
$\metfam{P}=\cl_{(\CPM(X),\tuni)}(\metfam{K})$
is compact.
Since uniform convergence implies uniform convergence on each compact set,
$\metfam{P}$
is also compact in
$\tco$.
Hence
$\metfam{K}$
is relatively compact in
$(\CPM(X),\tco)$.
By \Cref{prop:envelope},
each
$\rstr{\metfam{K}}{C_n^2}$
is totally bounded.

Since the sets
$C_n^2$
increase and cover
$X^2$,
for each
$(p,q)\in\metfam{P}^2$
the sequence
$a_n(p,q)$
is nondecreasing and
$\lim_{n\to\infty}a_n(p,q)=\truncdist{X}(p,q)$.
For every
$A\subseteq X^2$
and all
$p,q,f,g\in\CPM(X)$,
the triangle inequality and
$\pairdist{A}\le\truncdist{X}$
imply that
\begin{equation}\label{eq:finite-net-bound}
 \abs{\pairdist{A}(p,q)-\pairdist{A}(f,g)}
 \le\truncdist{X}(p,f)+\truncdist{X}(q,g).
\end{equation}
Thus
$\pairdist{A}$
is continuous on
$\metfam{P}^2$
with the product topology induced by
$\tuni$
on each factor.
Fix
$\varepsilon>0$.
For each
$n\in\indices$,
put
\[
 V_n=\{(p,q)\in\metfam{P}^2\mid \truncdist{X}(p,q)-a_n(p,q)<\varepsilon/2\}.
\]
By continuity of
$\truncdist{X}$
and
$a_n$,
each
$V_n$
is open.
By monotonicity and pointwise convergence of
$a_n$,
the sets
$\{V_n\}_{n\in\indices}$
form an increasing open cover of
$\metfam{P}^2$.
Since
$\metfam{P}^2$
is compact,
we can take a finite subcover.
Let
$N$
be the largest index in this subcover.
Then
$V_n=\metfam{P}^2$
for all
$n\ge N$.
In particular,
$\metfam{K}^2\subseteq V_n$,
so by \eqref{eq:inside-limit} the supremum in \eqref{eq:tail-defect} is at most
$\varepsilon/2$
for all
$n\ge N$.
Thus condition~\ref{exhaust:b} holds.

Conversely,
assume condition~\ref{exhaust:b}.
For any
$0<\varepsilon<1$,
choose
$n$
such that the supremum in \eqref{eq:tail-defect} is less than
$\varepsilon/2$.
Take a finite
$\varepsilon/2$-net
$\metfam{H}$
of
$\rstr{\metfam{K}}{C_n^2}$.
For each
$h\in\metfam{H}$,
take
$g_h\in\metfam{K}$
such that
$\rstr{g_h}{C_n^2}=h$
and put
$\metfam{G}=\{g_h\mid h\in\metfam{H}\}$.
For each
$d\in\metfam{K}$,
there exists
$h\in\metfam{H}$
such that
\[
 a_n(d,g_h)\le\supnorm{\rstr{d}{C_n^2}-h}{C_n^2}<\varepsilon/2.
\]
By \eqref{eq:inside-limit} and the choice of
$n$,
we have
$\truncdist{X}(d,g_h)<a_n(d,g_h)+\varepsilon/2<\varepsilon$.
Thus
$\metfam{G}$
is a finite
$\varepsilon$-net
of
$\metfam{K}$.
\end{proof}

We now choose a single compact set for each precision without assuming that
$X$
has an increasing compact cover.
For
$C\subseteq X$
and
$d,e\in\CPM(X)$,
the difference measured on pairs in
$C$
is
\[
 \pairdist{C^2}(d,e)=\min\left\{1,\sup_{x,y\in C}\abs{d(x,y)-e(x,y)}\right\}.
\]
In the following proposition we choose the same set
$C$
for all
$d,e\in\metfam{K}$
to approximate
$\truncdist{X}(d,e)$
by
$\pairdist{C^2}(d,e)$.

\begin{proposition}\label{prop:arbitrary-compacts}
Let
$X$
be a nonempty metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then the following three conditions are equivalent.
\begin{enumerate}[label=\textup{(C\arabic*)},ref=\textup{(C\arabic*)}]
\item\label{compact:total} \condname{Total boundedness on the whole space} The family
$\metfam{K}$
is totally bounded with respect to
$\truncdist{X}$.
\item\label{compact:restrictions} \condname{Approximation on compact sets} For every compact subset
$B$
of
$X$,
the family
$\rstr{\metfam{K}}{B^2}$
is totally bounded,
and for every
$\varepsilon>0$
there exists a compact subset
$C$
of
$X$
such that
\begin{equation}\label{eq:compact-deficit}
 \sup_{d,e\in \metfam{K}}\bigl(\truncdist{X}(d,e)-\pairdist{C^2}(d,e)\bigr)<\varepsilon.
\end{equation}
\item\label{compact:deficit} \condname{Approximation on finite sets} For every compact subset
$B$
of
$X$,
the family
$\rstr{\metfam{K}}{B^2}$
is totally bounded,
and for every
$\varepsilon>0$
there exists a finite subset
$C$
of
$X$
satisfying \eqref{eq:compact-deficit}.
\end{enumerate}
\end{proposition}
\begin{proof}[Proof of \Cref{prop:arbitrary-compacts}]
Assume condition~\ref{compact:total}.
By \Cref{lem:complete},
$\metfam{P}=\cl_{(\CPM(X),\tuni)}(\metfam{K})$
is compact in
$\tuni$
and hence in
$\tco$.
By \Cref{prop:envelope},
for every compact subset
$B$
of
$X$
the family
$\rstr{\metfam{K}}{B^2}$
is totally bounded.

Fix
$\varepsilon>0$.
For each
$(x,y)\in X^2$,
put
\[
 V_{x,y}=\{(p,q)\in\metfam{P}^2\mid
 \truncdist{X}(p,q)-\min\{1,\abs{p(x,y)-q(x,y)}\}<\varepsilon/2\}.
\]
Applying \eqref{eq:finite-net-bound} with
$A=\{(x,y)\}$,
we see that
$V_{x,y}$
is open in
$\metfam{P}^2$
with the product topology induced by
$\tuni$
on each factor.
For
$p,q\in\metfam{P}$,
the distance
$\truncdist{X}(p,q)$
is the supremum of
$\min\{1,\abs{p(x,y)-q(x,y)}\}$
over
$(x,y)\in X^2$.
Hence these open sets cover
$\metfam{P}^2$.
By compactness,
we can take a finite set
$I\subseteq X^2$
such that
\[
 \metfam{P}^2=\bigcup_{(x,y)\in I}V_{x,y}.
\]
Put
$C=\bigcup_{(x,y)\in I}\{x,y\}$.
Then
$C$
is finite and
$I\subseteq C^2$.
For each
$d,e\in\metfam{K}$,
take
$(x,y)\in I$
such that
$(d,e)\in V_{x,y}$.
Then
\[
 \truncdist{X}(d,e)-\pairdist{C^2}(d,e)
 \le \truncdist{X}(d,e)-\min\{1,\abs{d(x,y)-e(x,y)}\}<\varepsilon/2.
\]
Thus the supremum in \eqref{eq:compact-deficit} is at most
$\varepsilon/2$,
and we obtain condition~\ref{compact:deficit}.

Since every finite set is compact,
condition~\ref{compact:deficit} implies condition~\ref{compact:restrictions}.
Finally,
assume condition~\ref{compact:restrictions}.
For
$\varepsilon>0$,
choose a compact set
$C$
such that the supremum in \eqref{eq:compact-deficit} is less than
$\varepsilon/2$.
For each member of a finite
$\varepsilon/2$-net
of
$\rstr{\metfam{K}}{C^2}$,
choose one extension in
$\metfam{K}$.
Let
$\metfam{G}$
be the set of these extensions.
For each
$d\in\metfam{K}$,
some
$g\in\metfam{G}$
satisfies
\[
 \truncdist{X}(d,g)<\pairdist{C^2}(d,g)+\varepsilon/2
 \le\supnorm{\rstr{d}{C^2}-\rstr{g}{C^2}}{C^2}+\varepsilon/2<\varepsilon.
\]
Thus
$\metfam{G}$
is a finite
$\varepsilon$-net
of
$\metfam{K}$,
and condition~\ref{compact:total} holds.
\end{proof}

In \Cref{prop:arbitrary-compacts} we approximated
$\truncdist{X}(d,e)$
using values on a finite set.
In the next proposition we choose finitely many points from a dense set and require that if the distance matrices of
$d$
and
$e$
on these points are close,
then
$d$
and
$e$
are uniformly close.
\begin{proposition}\label{prop:finite-matrix}
Let
$S$
be a dense subset of a nonempty metrizable space
$X$
and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If
$S$
is countable,
fix an enumeration of
$S$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{matrix:a} \condname{Total boundedness} The family
$\metfam{K}$
is totally bounded with respect to
$\truncdist{X}$.
\item\label{matrix:b} \condname{Pointwise boundedness and an estimate using finite distance matrices} Both of the following conditions hold.
\begin{enumerate}[leftmargin=*,label=\textup{(F\arabic*)},ref=\textup{(F\arabic*)}]
\item\label{fin:bounds} For each
$x,y\in S$,
we have
$\sup_{d\in \metfam{K}}d(x,y)<\infty$.
\item\label{fin:matrix} For each
$0<\varepsilon<1$,
there exists a nonempty finite set
$F\subseteq S$
such that for all
$d,e\in \metfam{K}$
we have
\[
 \max_{x,y\in F}\abs{d(x,y)-e(x,y)}\le\varepsilon/2
 \quad\Longrightarrow\quad \yometdis{X}(d,e)<\varepsilon.
\]
If
$S$
is countable,
we require
$F$
to be the set of points in a finite initial segment of the fixed enumeration.
\end{enumerate}
\end{equivconds}
\end{proposition}
\begin{proof}[Proof of \Cref{prop:finite-matrix}]
Assume condition~\ref{matrix:a}.
By \Cref{lem:complete},
$\metfam{P}=\cl_{(\CPM(X),\tuni)}(\metfam{K})$
is compact as the closure of a totally bounded set in a complete metric space.
For each
$x,y\in S$,
the map
$\metfam{P}\to\R$
defined by
$p\mapsto p(x,y)$
is continuous,
and hence its image is bounded.
Thus condition~\ref{fin:bounds} holds.

Fix
$0<\varepsilon<1$
and put
\[
 L_\varepsilon=\{(p,q)\in \metfam{P}^2\mid\truncdist{X}(p,q)\ge\varepsilon\}.
\]
Since
$L_\varepsilon$
is closed in
$\metfam{P}^2$,
it is compact.
For each
$(p,q)\in L_\varepsilon$,
we have
$\sup_{x,y\in X}\abs{p(x,y)-q(x,y)}\ge\varepsilon$.
Hence the set of pairs
$(x,y)$
satisfying
$\abs{p(x,y)-q(x,y)}>\varepsilon/2$
is nonempty.
By continuity of
$p$
and
$q$,
this set is open in
$X^2$
and meets the dense set
$S^2$.
For each
$(x,y)\in S^2$,
put
\[
 V_{x,y}=\{(p,q)\in L_\varepsilon\mid \abs{p(x,y)-q(x,y)}>\varepsilon/2\}.
\]
Since each point evaluation is continuous,
$\{V_{x,y}\}_{(x,y)\in S^2}$
is an open cover of
$L_\varepsilon$.
By compactness,
there exists a finite set
$I\subseteq S^2$
such that
\[
 L_\varepsilon=\bigcup_{(x,y)\in I}V_{x,y}.
\]
If
$L_\varepsilon=\EmptySet$,
we can take any singleton in
$S^2$
as
$I$.
Thus
$F=\bigcup_{(x,y)\in I}\{x,y\}$
is a nonempty finite set.
If
$d,e\in\metfam{K}$
satisfy
$\abs{d(x,y)-e(x,y)}\le\varepsilon/2$
on
$F^2$,
then
$(d,e)\notin V_{x,y}$
for every
$(x,y)\in I$.
Thus
$(d,e)\notin L_\varepsilon$,
so
$\yometdis{X}(d,e)=\truncdist{X}(d,e)<\varepsilon$.

If
$S$
is countable,
take a finite initial segment of the fixed enumeration containing every point of
$F$.
Let
$F_*$
be the set of points in this segment.
For all
$d,e\in\metfam{K}$,
we have
\[
 \max_{x,y\in F}\abs{d(x,y)-e(x,y)}
 \le\max_{x,y\in F_*}\abs{d(x,y)-e(x,y)}.
\]
Hence the implication still holds with
$F_*$
in place of
$F$.
This proves condition~\ref{fin:matrix}.

Conversely,
assume condition~\ref{matrix:b}.
For any
$0<\varepsilon<1$,
take
$F$
as in condition~\ref{fin:matrix}.
By condition~\ref{fin:bounds},
the family
$\rstr{\metfam{K}}{F^2}$
is a bounded subset of the finite-dimensional space
$\R^{F^2}$
and hence is totally bounded with respect to the maximum norm.
Choose a finite subset
$\metfam{G}\subseteq\metfam{K}$
by taking one extension of each member of a finite
$\varepsilon/2$-net
of
$\rstr{\metfam{K}}{F^2}$.
For each
$d\in\metfam{K}$,
there exists
$g\in\metfam{G}$
such that
\[
 \max_{x,y\in F}\abs{d(x,y)-g(x,y)}<\varepsilon/2.
\]
By condition~\ref{fin:matrix},
$\truncdist{X}(d,g)\le\yometdis{X}(d,g)<\varepsilon$.
Thus
$\metfam{G}$
is a finite
$\varepsilon$-net
of
$\metfam{K}$.
Since
$0<\varepsilon<1$
was arbitrary,
condition~\ref{matrix:a} holds.
\end{proof}

\subsection{Measures of noncompactness of families of restrictions}
We now study total boundedness by covering a family of metrics by finitely many subfamilies and estimating their diameters.

Following Kuratowski (see \cite[p.~303, Definition]{Kuratowski1930}),
we define the \emph{Kuratowski measure of noncompactness} of a bounded metric space
$\MetricSpace{E}{d}$
by
\[
 \alpha(E)=\inf\left\{r>0\;\middle|\;
 \begin{array}{@{}l@{}}
   \exists\,m\in\indices,\ \exists\,E_0,\ldots,E_m\subseteq E,\\[2pt]
   \displaystyle E=\bigcup_{i=0}^{m}E_i,\quad
   \diam_d E_i<r\quad(0\le i\le m)
 \end{array}\right\}.
\]
We write
$\alpha(E,d)$
when we specify the metric.
For subsets of
$E$
we use the restriction of
$d$.
Kuratowski used this measure to study intersections of decreasing sequences of closed sets (see \cite[pp.~302--303, Theorems~1 and~$1'$]{Kuratowski1930}).

For a nonempty bounded subset
$B$
of a metric space
$\MetricSpace{E}{d}$,
we define the \emph{Hausdorff measure of noncompactness} of
$B$
by
\[
 \chi(B)=\inf\left\{r>0\;\middle|\;
 \begin{array}{@{}l@{}}
   \exists\,m\in\indices,\ \exists\,x_0,\ldots,x_m\in E,\\[2pt]
   \displaystyle B\subseteq\bigcup_{i=0}^{m}\yoopenball{x_i}{r}{d}
 \end{array}\right\}.
\]
The centers for
$\chi(B)$
may lie anywhere in
$E$.
Those of a finite
$\varepsilon$-net
of
$B$
must lie in
$B$.
We compare our convention on radii with that of Banaś (see \cite[pp.~131--132]{Banas1980}).

\begin{lemma}\label{lem:hausdorff-radii}
Let
$\MetricSpace{E}{d}$
be a metric space and let
$B$
be a nonempty bounded subset of
$E$.
Let
$c$
be the infimum of all
$r>0$
for which
$B$
can be covered by finitely many balls,
open or closed,
each of radius less than
$r$.
Then
$c=\chi(B)$.
\end{lemma}
\begin{proof}[Proof of \Cref{lem:hausdorff-radii}]
If finitely many balls of radii less than
$r$
cover
$B$,
then the open balls of radius
$r$
with the same centers also cover
$B$.
Hence
$\chi(B)\le r$
and thus
$\chi(B)\le c$.
Conversely,
if finitely many open balls of radius
$r$
cover
$B$,
then
$c\le s$
for every
$s>r$.
Hence
$c\le r$,
and taking the infimum over such
$r$
yields
$c\le\chi(B)$.
\end{proof}

If
$\MetricSpace{E}{d}$
is complete,
then
$\chi(B)\le\alpha(B)\le2\chi(B)$
(see \cite[Chapter~8, pp.~73--74]{GoebelKirk1990}).
We use
$\alpha$
to compare the diameters of subfamilies before and after restriction.

The arguments of
$\pairdist{A}$
are functions on
$X^2$.
We next define a metric whose arguments are the restrictions to
$A$.

\begin{definition}\leavevmode\label{def:restriction-noncompactness}
Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$
and let
$A\subseteq X^2$.
For all
$f,g\in\rstr{\metfam{K}}{A}$,
define the metric
$\restrdist{A}$
on
$\rstr{\metfam{K}}{A}$
by
\[
 \restrdist{A}(f,g)=\sup_{(x,y)\in A}\min\{1,\abs{f(x,y)-g(x,y)}\}.
\]
We call the Kuratowski measure of noncompactness
\[
 \restalpha{A}(\metfam{K})=\alpha(\rstr{\metfam{K}}{A},\restrdist{A})
\]
the \emph{measure of noncompactness of the family of restrictions} of
$\metfam{K}$
to
$A$.
\end{definition}

When
$A=C^2$
for a compact set
$C$,
we compare the two metrics
$\restrdist{C^2}$
and
$\uniformdist{C}$
on the family of restrictions.

\begin{lemma}\label{lem:restriction-uniform}
Let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$
and let
$C$
be a compact subset of
$X$.
Then for all
$f,g\in\rstr{\metfam{K}}{C^2}$
we have
\[
 \restrdist{C^2}(f,g)=\min\{1,\uniformdist{C}(f,g)\}.
\]
\end{lemma}
\begin{proof}[Proof of \Cref{lem:restriction-uniform}]
If
$C\ne\EmptySet$,
then the continuous function
$\abs{f-g}$
attains its maximum
$\uniformdist{C}(f,g)$
at some point of the compact set
$C^2$.
At this point
$\min\{1,\abs{f-g}\}$
also attains its maximum
$\min\{1,\uniformdist{C}(f,g)\}$.
If
$C=\EmptySet$,
then both sides are zero by our convention on suprema over the empty set.
\end{proof}

In the next example,
the family of restrictions to
$T_n$
has positive diameter and measure of noncompactness zero for every
$n$.

\begin{example}\label{ex:real-tail}
Let
$X=\R$.
For
$s\in[0,1]$
and
$x,y\in\R$,
put
$d_s(x,y)=\abs{x-y}+s\min\{1,\abs{x-y}\}$
and let
$\metfam{K}=\{d_s\mid 0\le s\le1\}$.
Then
$\metfam{K}$
is compact in the uniform topology.
For each
$n\in\indices$,
put
$C_n=[-(n+1),n+1]$.
Then
$a_n(d_s,d_t)=b_n(d_s,d_t)$
for all
$n\in\indices$
and
$s,t\in[0,1]$.
For every
$n\in\indices$,
the family
$\rstr{\metfam{K}}{T_n}$
has diameter
$1$
with respect to
$\restrdist{T_n}$,
and
$\restalpha{T_n}(\metfam{K})=0$.
\end{example}
\begin{proof}[Proof of \Cref{ex:real-tail}]
Both
$(x,y)\mapsto\abs{x-y}$
and
$(x,y)\mapsto\min\{1,\abs{x-y}\}$
are metrics on
$\R$.
Thus
$d_s$
is a metric,
and
$\abs{x-y}\le d_s(x,y)\le2\abs{x-y}$
implies that
$d_s\in\Met(\R)$.
For any
$s,t\in[0,1]$
and
$x,y\in\R$,
we have
$\abs{d_s(x,y)-d_t(x,y)}=\abs{s-t}\min\{1,\abs{x-y}\}$.
The maximum is attained at
$(0,1)$,
so
$\truncdist{\R}(d_s,d_t)=\abs{s-t}$.
Putting
$r(s,t)=\abs{s-t}$,
we see that the map
$\MetricSpace{[0,1]}{r}\to\MetricSpace{\Met(\R)}{\truncdist{\R}}$
defined by
$s\mapsto d_s$
is an isometric embedding.
Hence its image
$\metfam{K}$
is compact.

The pair
$(0,1)$
belongs to
$C_n^2$
and the pair
$(n+1,n+2)$
belongs to
$T_n$.
At both pairs the difference is
$\abs{s-t}$.
Thus
$a_n(d_s,d_t)=b_n(d_s,d_t)=\abs{s-t}$.
Moreover,
for all
$s,t\in[0,1]$
we have
\[
 \restrdist{T_n}(\rstr{d_s}{T_n},\rstr{d_t}{T_n})=b_n(d_s,d_t)=\abs{s-t}.
\]
It follows that
$\MetricSpace{\rstr{\metfam{K}}{T_n}}{\restrdist{T_n}}$
is isometric to
$\MetricSpace{[0,1]}{r}$.
Thus the family of restrictions is a compact metric space of diameter
$1$.
For any
$\varepsilon>0$,
cover it by open balls of radius
$\varepsilon/3$
and take a finite subcover.
Since each ball has diameter at most
$2\varepsilon/3$,
we obtain
$\restalpha{T_n}(\metfam{K})=0$.
\end{proof}

\subsection{Total boundedness and the decomposition formula}
Splitting the pairs into
$C_n^2$
and
$T_n$,
we show that the measure of noncompactness of a family of metrics is the larger of the two measures of noncompactness of its restrictions.
Passing to the limit in this equality,
we obtain the following decomposition.
\begin{proposition}\label{prop:noncompactness}
Let
$\{C_n\}_{n\in\indices}$
be an increasing compact cover of
$X$
and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then
\[
 \restalpha{X^2}(\metfam{K})=
 \max\left\{\sup_{n\in\indices}\restalpha{C_n^2}(\metfam{K}),\
            \lim_{n\to\infty}\restalpha{T_n}(\metfam{K})\right\}.
\]
\end{proposition}
\begin{proof}[Proof of \Cref{prop:noncompactness}]
For
$A\subseteq X^2$,
define the restriction map
$R\colon\metfam{K}\to\rstr{\metfam{K}}{A}$
by
$R(d)=\rstr{d}{A}$.
If
$A=X^2$,
then
$R$
is the identity map and
$\restalpha{X^2}(\metfam{K})=\alpha(\metfam{K},\truncdist{X})$.
If
$A=\EmptySet$,
then the image is a singleton and
$\restalpha{A}(\metfam{K})=0$.

In general,
$R$
is surjective and
$\restrdist{A}(R(d),R(e))=\pairdist{A}(d,e)$
for all
$d,e\in\metfam{K}$.
Thus for
$\metfam{B}\subseteq\metfam{K}$
and
$\metfam{D}\subseteq\rstr{\metfam{K}}{A}$,
we have
\[
 \diam_{\restrdist{A}} R(\metfam{B})=\diam_{\pairdist{A}} \metfam{B},\qquad
 \diam_{\pairdist{A}} R^{-1}(\metfam{D})=\diam_{\restrdist{A}}\metfam{D}.
\]
Taking the images or inverse images of the members of a cover,
we see that
$\restalpha{A}(\metfam{K})$
is the infimum of all
$r>0$
for which
$\metfam{K}$
can be covered by finitely many subfamilies of diameter less than
$r$
with respect to
$\pairdist{A}$.

Using covers of
$\metfam{K}$
itself,
we can now compare restrictions to different sets.
Indeed,
if
$A\subseteq B\subseteq X^2$,
then
$\pairdist{A}\le\pairdist{B}$.
Thus each subfamily of diameter less than
$r$
with respect to
$\pairdist{B}$
also has diameter less than
$r$
with respect to
$\pairdist{A}$.
It follows that
\begin{equation}\label{eq:restriction-monotonicity}
 \restalpha{A}(\metfam{K})\le\restalpha{B}(\metfam{K}).
\end{equation}
In particular,
for each
$n$
we have
$\max\{\restalpha{C_n^2}(\metfam{K}),\restalpha{T_n}(\metfam{K})\}\le\restalpha{X^2}(\metfam{K})$.

To prove the reverse inequality,
fix
$n$
and take any
$r$
such that
\[
 r>\max\{\restalpha{C_n^2}(\metfam{K}),\restalpha{T_n}(\metfam{K})\}.
\]
Since
$\restalpha{C_n^2}(\metfam{K})<r$,
we can take a finite cover
$\{\metfam{A}_i\}_{i\in I}$
of
$\metfam{K}$
with
$\diam_{a_n}\metfam{A}_i<r$
for all
$i\in I$.
Since
$\restalpha{T_n}(\metfam{K})<r$,
we can also take a finite cover
$\{\metfam{B}_j\}_{j\in J}$
of
$\metfam{K}$
with
$\diam_{b_n}\metfam{B}_j<r$
for all
$j\in J$.
Then
$\metfam{K}=\bigcup_{(i,j)\in I\times J}(\metfam{A}_i\cap \metfam{B}_j)$.
Since
$\truncdist{X}=\max\{a_n,b_n\}$,
for each nonempty intersection
$\metfam{A}_i\cap \metfam{B}_j$
we have
\[
 \diam_{\truncdist{X}}(\metfam{A}_i\cap \metfam{B}_j)
 \le\max\{\diam_{a_n}\metfam{A}_i,\diam_{b_n}\metfam{B}_j\}<r.
\]
Thus
$\restalpha{X^2}(\metfam{K})\le r$.
Since
$r$
was arbitrary,
we obtain
\begin{equation}\label{eq:split-alpha}
 \restalpha{X^2}(\metfam{K})=\max\{\restalpha{C_n^2}(\metfam{K}),\restalpha{T_n}(\metfam{K})\}.
\end{equation}
Applying \eqref{eq:restriction-monotonicity} to the inclusions
$C_n^2\subseteq C_{n+1}^2$
and
$T_{n+1}\subseteq T_n$,
we have
\[
 \restalpha{C_n^2}(\metfam{K})\le\restalpha{C_{n+1}^2}(\metfam{K}),\qquad
 \restalpha{T_{n+1}}(\metfam{K})\le\restalpha{T_n}(\metfam{K}).
\]
Both sequences are monotone and take values in
$[0,1]$.
Thus
$\restalpha{C_n^2}(\metfam{K})$
increases to its supremum
$\sup_{m\in\indices}\restalpha{C_m^2}(\metfam{K})$,
while
$\restalpha{T_n}(\metfam{K})$
decreases to a limit.
Since the maximum is a continuous function of two variables,
letting
$n\to\infty$
in \eqref{eq:split-alpha} proves the proposition.
\end{proof}

If each family of restrictions to
$C_n^2$
is totally bounded,
it remains to approximate the metrics on pairs in
$T_n$.
Recall that for
$n\in\indices$
and
$d,e\in\CPM(X)$,
the pseudometric
$b_n$
is defined by
\[
 b_n(d,e)=\pairdist{T_n}(d,e)
 =\sup_{(x,y)\in X^2\setminus C_n^2}\min\{1,\abs{d(x,y)-e(x,y)}\}.
\]

\begin{corollary}\label{cor:exterior}
Let
$\{C_n\}_{n\in\indices}$
be an increasing compact cover of
$X$
and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If
$\rstr{\metfam{K}}{C_n^2}$
is totally bounded with respect to
$\uniformdist{C_n}$
for every
$n\in\indices$,
then the following two conditions are equivalent.
\begin{equivconds}
\item\label{outside:a} \condname{Total boundedness on the whole space} The family
$\metfam{K}$
is totally bounded with respect to
$\truncdist{X}$.
\item\label{outside:b} \condname{Finite approximation on $T_n$} For each
$\varepsilon>0$
there exist
$n\in\indices$
and a nonempty finite set
$\metfam{G}\subseteq\metfam{K}$
such that for every
$d\in\metfam{K}$
we have
\[
 \min_{g\in\metfam{G}} b_n(d,g)<\varepsilon.
\]
\end{equivconds}
\end{corollary}
\begin{proof}[Proof of \Cref{cor:exterior}]
Assume condition~\ref{outside:a}.
For each
$\varepsilon>0$,
let
$\metfam{G}$
be a finite
$\varepsilon$-net
of
$\metfam{K}$
with respect to
$\truncdist{X}$.
Since
$b_0\le\truncdist{X}$,
we obtain condition~\ref{outside:b} by taking
$n=0$.

Conversely,
assume condition~\ref{outside:b}.
A bounded metric space
$\MetricSpace{E}{d}$
is totally bounded if and only if
$\alpha(E,d)=0$.
Indeed,
assume that
$E$
is totally bounded.
For each
$\varepsilon>0$,
take a finite
$\varepsilon/3$-net
of
$E$.
The open balls of radius
$\varepsilon/3$
centered at the points of this net cover
$E$,
and each has diameter at most
$2\varepsilon/3$.
Conversely,
if
$\alpha(E,d)=0$,
then for every
$\varepsilon>0$
we can cover
$E$
by finitely many subsets of diameter less than
$\varepsilon$.
Choosing a point from each nonempty member of this cover,
we obtain a finite
$\varepsilon$-net.

For each
$n\in\indices$,
the family
$\rstr{\metfam{K}}{C_n^2}$
is totally bounded with respect to
$\uniformdist{C_n}$,
and hence also with respect to
$\restrdist{C_n^2}$
by \Cref{lem:restriction-uniform}.
Thus
$\restalpha{C_n^2}(\metfam{K})=0$.
By \eqref{eq:split-alpha} in the proof of \Cref{prop:noncompactness},
for every
$n\in\indices$
we have
\[
 \alpha(\metfam{K},\truncdist{X})=\restalpha{X^2}(\metfam{K})=\restalpha{T_n}(\metfam{K}).
\]

For any
$\varepsilon>0$,
apply condition~\ref{outside:b} with
$\varepsilon/3$
to obtain
$n$
and
$\metfam{G}$.
For each
$g\in\metfam{G}$,
put
$\metfam{B}_g=\{d\in\metfam{K}\mid b_n(d,g)<\varepsilon/3\}$.
By condition~\ref{outside:b},
$\metfam{K}=\bigcup_{g\in\metfam{G}}\metfam{B}_g$.
For each
$g\in\metfam{G}$,
the triangle inequality implies that
\[
 \diam_{\restrdist{T_n}}(\rstr{\metfam{B}_g}{T_n})=\diam_{b_n}\metfam{B}_g\le 2\varepsilon/3<\varepsilon.
\]
Thus
$\alpha(\metfam{K},\truncdist{X})=\restalpha{T_n}(\metfam{K})\le\varepsilon$.
Since
$\varepsilon$
was arbitrary,
we obtain
$\alpha(\metfam{K},\truncdist{X})=0$,
which proves condition~\ref{outside:a}.
\end{proof}

The next example shows why we must also consider pairs with just one point outside
$C_n$.
\begin{example}\label{ex:mixed}
Let
$X=\indices$
be discrete.
For each
$n\in\indices$,
put
$C_n=\{0,\ldots,n\}$.
For each
$m\in\indices$,
let
$d_m$
be the metric obtained from the discrete metric by changing only the distance between
$0$
and
$m+1$
to
$2$.
Put
$\metfam{K}=\{d_m\mid m\in\indices\}$.
For every
$n\in\indices$,
$\rstr{\metfam{K}}{C_n^2}$
is finite and all members of
$\metfam{K}$
agree on
$(X\setminus C_n)^2$.
Nevertheless,
$\restalpha{T_n}(\metfam{K})=\restalpha{X^2}(\metfam{K})=1$
for every
$n\in\indices$,
and
$\metfam{K}$
is not totally bounded with respect to
$\truncdist{X}$.
\end{example}
\begin{proof}[Proof of \Cref{ex:mixed}]
The distances between three distinct points lie in
$[1,2]$,
so the triangle inequality holds.
Every open ball of radius
$1$
in
$\MetricSpace{X}{d_m}$
is a singleton.
Thus
$d_m\in\Met(X)$.
If
$m+1>n$,
then
$\rstr{d_m}{C_n^2}$
is the discrete metric on
$C_n$.
There are at most
$n$
remaining indices
$m$,
so
$\rstr{\metfam{K}}{C_n^2}$
is finite and
$\restalpha{C_n^2}(\metfam{K})=0$.
Moreover,
since
$0\in C_n$,
the set
$(X\setminus C_n)^2$
contains no pair at which we changed the distance.

For
$m\ne\ell$,
comparison at the pair
$(0,m+1)$
shows that
$\truncdist{X}(d_m,d_\ell)=1$.
For each
$n$,
the metrics
$d_n$
and
$d_{n+1}$
agree on
$C_n^2$
and differ by
$1$
at
$(0,n+1)\in T_n$.
Thus
$a_n(d_n,d_{n+1})=0$
and
$b_n(d_n,d_{n+1})=1$,
so the supremum in \eqref{eq:tail-defect} equals
$1$
for every
$n$.

There are infinitely many indices
$m$
with
$m+1>n$.
For two distinct such indices
$m,\ell$,
we have
$\restrdist{T_n}(\rstr{d_m}{T_n},\rstr{d_\ell}{T_n})=1$.
Hence finitely many sets of diameter less than
$1$
cannot cover this family of restrictions.
For any
$r>1$,
the entire family of restrictions is a single set of diameter less than
$r$.
Thus
$\restalpha{T_n}(\metfam{K})=1$.
Since the distance between any two distinct members of
$\metfam{K}$
on the whole space is also
$1$,
the same argument yields
$\restalpha{X^2}(\metfam{K})=1$.
Moreover,
every open ball of radius
$1/2$
in
$\MetricSpace{\Met(X)}{\truncdist{X}}$
contains at most one member of
$\metfam{K}$.
Hence
$\metfam{K}$
is not totally bounded.
\end{proof}

Finally,
we use Ambrosetti's theorem to show that if
$\metfam{K}$
has a common upper bound,
then the supremum of the measures of noncompactness on
$C_n^2$
in \Cref{prop:noncompactness} is zero.
We use the version for compact metric spaces stated in the remark following the theorem for compact intervals (see \cite[p.~355, Theorem~2.3 and the following remark]{Ambrosetti1967}).

\begin{theorem}[Ambrosetti]\label{thm:ambrosetti}
Let
$\MetricSpace{I}{r}$
be a nonempty compact metric space,
let
$E$
be a Banach space,
and let
$H$
be a nonempty subset of
$\contfunc{I}{E}$.
If
$H$
is bounded in the uniform norm and equicontinuous,
then
\[
 \alpha(H)=\sup_{t\in I}\alpha(\{f(t)\mid f\in H\}).
\]
Here we use the uniform metric on the left and the metric induced by the norm of
$E$
on the right.
\end{theorem}

\begin{corollary}\leavevmode\label{cor:dominated-tail}
Let
$\{C_n\}_{n\in\indices}$
be an increasing compact cover of
$X$
and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If
$\metfam{K}$
has a common upper bound
$\rho\in\Met(X)$,
then
\[
 \restalpha{X^2}(\metfam{K})=\lim_{n\to\infty}\restalpha{T_n}(\metfam{K}).
\]
\end{corollary}
\begin{proof}[Proof of \Cref{cor:dominated-tail}]
Fix
$n\in\indices$.
For
$(x,y),(z,w)\in C_n^2$,
define a metric on
$C_n^2$
by
$r((x,y),(z,w))=\rho(x,z)+\rho(y,w)$.
Then
$\MetricSpace{C_n^2}{r}$
is compact.
Put
$\metfam{F}=\rstr{\metfam{K}}{C_n^2}$.

For every
$f\in\metfam{F}$
and
$(x,y)\in C_n^2$,
we have
$0\le f(x,y)\le\rho(x,y)\le\diam_\rho C_n$.
Thus
$\metfam{F}$
is bounded in the uniform norm.
At each
$(x,y)\in C_n^2$
the set of values is contained in the interval
$[0,\rho(x,y)]$.
For any
$s>0$
we can cover this interval by finitely many intervals of length less than
$s$,
so the Kuratowski measure of noncompactness of the set of values is zero.
Moreover,
by \eqref{eq:two-pairs},
the family
$\metfam{F}$
is equicontinuous.
Applying \Cref{thm:ambrosetti} with
$\MetricSpace{I}{r}=\MetricSpace{C_n^2}{r}$,
$E=\R$
and
$H=\metfam{F}$,
we obtain
\[
 \alpha(\metfam{F},\uniformdist{C_n})=\sup_{(x,y)\in C_n^2}\alpha(\{f(x,y)\mid f\in\metfam{F}\})=0.
\]

The metric in \Cref{def:restriction-noncompactness} is
$\restrdist{C_n^2}$.
By \Cref{lem:restriction-uniform},
for all
$f,g\in\metfam{F}$
we have
\[
 \restrdist{C_n^2}(f,g)
 =\min\{1,\uniformdist{C_n}(f,g)\}
 \le \uniformdist{C_n}(f,g).
\]
Thus for any finite cover of
$\metfam{F}$,
the diameter of each member with respect to
$\restrdist{C_n^2}$
is at most its diameter with respect to
$\uniformdist{C_n}$.
Hence
\[
 \restalpha{C_n^2}(\metfam{K})
 =\alpha(\metfam{F},\restrdist{C_n^2})
 \le\alpha(\metfam{F},\uniformdist{C_n})=0.
\]
This holds for every
$n\in\indices$,
so \Cref{prop:noncompactness} proves the assertion.
\end{proof}

\section{Relative compactness on special classes of spaces}\label{sec:compactopen}
We now consider how properties of
$X$
affect the two criteria for relative compactness.
We first reduce the number of separation conditions in the uniform topology and then study subsequences and length metrics in the compact-open topology.

\subsection{Countably many separation conditions on \texorpdfstring{$\sigma$}{σ}-compact spaces}
If
$X$
is
$\sigma$-compact
and condition~\ref{cond:tot} holds,
we can replace condition~\ref{cond:sep} by countably many conditions.

Koshino proved that for a
$\sigma$-compact
metrizable space
$X$
the set of all bounded admissible metrics on
$X$
is a
$G_\delta$
set in the space of bounded continuous real-valued functions on
$X^2$
with the uniform topology (see \cite[Proposition~3, pp.~166--167]{KoshinoUniform}).
In the proof he fixes a bounded admissible metric
$d_X$
and a countable cover
$\{C_j\}_{j\in\indices}$
of
$X$
by compact sets.
He uses the following property,
denoted by
$(*)$
in that paper.
For every bounded admissible metric
$d$
and every
$j,k\in\indices$,
there exists
$s>0$
such that for all
$x\in C_j$
and
$y\in X$
we have
\[
 d(x,y)<s\quad\Longrightarrow\quad d_X(x,y)+s<2^{-k}.
\]

In the following proposition we fix an admissible metric
$\rho_0$.
For each fixed pair
$j,k\in\indices$,
we require a positive lower bound on
$d(x,y)$
valid for all
$d\in\metfam{K}$
and all
$x\in C_j$
and
$y\in X$
with
$\rho_0(x,y)\ge 2^{-k}$.
The metrics may be unbounded and the interiors of the members of the cover need not cover
$X$.
\begin{proposition}\label{prop:countable-separation}
Let
$X$
be a metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Let
$\{C_j\}_{j\in\indices}$
be an increasing sequence of compact subsets of
$X$
covering
$X$.
Here we allow
$C_j=\EmptySet$.
Fix any
$\rho_0\in\Met(X)$.
If
$\metfam{K}$
is totally bounded with respect to
$\truncdist{X}$,
then the following two conditions are equivalent.
\begin{equivconds}
\item\label{gap:a} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tuni)$.
\item\label{gap:b} \condname{Separation on each member of the cover} For every
$j,k\in\indices$,
we have
\begin{equation}\label{eq:countable-gap}
 \inf\{d(x,y)\mid d\in \metfam{K},\ x\in C_j,\ y\in X,\ \rho_0(x,y)\ge 2^{-k}\}>0.
\end{equation}
\end{equivconds}
\end{proposition}
\begin{proof}[Proof of \Cref{prop:countable-separation}]
Assume condition~\ref{gap:a}.
We prove condition~\ref{gap:b}.
For the sake of contradiction,
suppose that for some
$j,k\in\indices$
the infimum in \eqref{eq:countable-gap} is zero.
Since the infimum over the empty set is
$+\infty$,
the set of pairs in this infimum is nonempty.
For each
$i\in\indices$,
choose
$d_i\in\metfam{K}$,
$x_i\in C_j$
and
$y_i\in X$
such that
$\rho_0(x_i,y_i)\ge2^{-k}$
and
$d_i(x_i,y_i)<2^{-i}$.

Put
$\metfam{L}=\cl_{(\Met(X),\tuni)}(\metfam{K})$.
The product
$\metfam{L}\times C_j$
is compact and metrizable.
Thus some subsequence
$\{(d_{i_\ell},x_{i_\ell})\}_{\ell\in\indices}$
converges to a point
$(d,x)\in\metfam{L}\times C_j$.
For all sufficiently large
$\ell$,
we have
$\yometdis{X}(d,d_{i_\ell})=\truncdist{X}(d,d_{i_\ell})<1$.
Uniform convergence to
$d$
allows us to estimate the distance at the varying pair
$(x_{i_\ell},y_{i_\ell})$.
By the triangle inequality,
we have
\[
 d(x,y_{i_\ell})\le d(x,x_{i_\ell})+
     \yometdis{X}(d,d_{i_\ell})+d_{i_\ell}(x_{i_\ell},y_{i_\ell})\longrightarrow 0.
\]
Since
$d$
is admissible,
$y_{i_\ell}$
converges to
$x$
in the original topology.
Since
$\rho_0$
is also admissible and
$x_{i_\ell}\to x$,
we obtain
\[
 2^{-k}\le\rho_0(x_{i_\ell},y_{i_\ell})
 \le\rho_0(x_{i_\ell},x)+\rho_0(x,y_{i_\ell})\longrightarrow0,
\]
a contradiction.

Conversely,
assume condition~\ref{gap:b}.
Fix
$x\in X$
and an open neighborhood
$U\ne X$
of
$x$.
Take
$j$
such that
$x\in C_j$
and
$k$
such that
$\yoopenball{x}{2^{-k}}{\rho_0}\subseteq U$.
For every
$y\notin U$,
we have
$\rho_0(x,y)\ge2^{-k}$.
Thus the infimum in \eqref{eq:countable-gap} is a positive lower bound for the infimum in condition~\ref{cond:sep}.
Since condition~\ref{cond:tot} holds by assumption,
\Cref{thm:uniform} implies condition~\ref{gap:a}.
\end{proof}

\subsection{Sequential criteria on separable spaces}
Consider a family of admissible metrics with a common upper bound.
If
$X$
is separable,
then each element of the pointwise closure is determined by its values on pairs of points of a countable dense subset.

\begin{lemma}\label{lem:separable-hull}
Let
$X$
be a separable metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If
$\metfam{K}$
has a common upper bound,
then
$\ptcl{\metfam{K}}$
is compact and metrizable in the topology
$\tco$.
\end{lemma}
\begin{proof}[Proof of \Cref{lem:separable-hull}]
Let
$S$
be a countable dense subset of
$X$.
Put
$\metfam{H}=\ptcl{\metfam{K}}$.
By \Cref{lem:dominated-closure},
we have
$\metfam{H}=\cl_{(\CPM(X),\tco)}(\metfam{K})$.
Thus every member of
$\metfam{H}$
is continuous,
and by \Cref{prop:envelope},
$\metfam{H}$
is compact in
$\tco$.
Equip
$\R^{S^2}$
with the product topology.
Consider the restriction map
\[
 P_S\colon \metfam{H}\to\R^{S^2},\qquad P_S(p)=\rstr{p}{S^2}.
\]
Each coordinate is a point evaluation,
so
$P_S$
is continuous.
If
$p,q\in\metfam{H}$
agree on
$S^2$,
then by density of
$S^2$
and continuity of
$p$
and
$q$
they agree on
$X^2$.
Thus
$P_S$
is injective.
Since its domain is compact and its codomain is Hausdorff,
$P_S$
is a homeomorphism onto its image.
The space
$\R^{S^2}$
is metrizable as a countable product of real lines.
Thus
$\metfam{H}$
is metrizable since it is homeomorphic to the subspace
$P_S(\metfam{H})$.
\end{proof}

We first allow the limit of a subsequence to be any admissible metric.
\begin{corollary}\label{cor:sequential}
Let
$X$
be a separable metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{relseq:a} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tco)$.
\item\label{relseq:b} \condname{A subsequence with limit in $\Met(X)$} Every sequence in
$\metfam{K}$
has a subsequence converging in
$\tco$
to an element of
$\Met(X)$.
\end{equivconds}
\end{corollary}
\begin{proof}[Proof of \Cref{cor:sequential}]
Put
$\metfam{H}=\ptcl{\metfam{K}}$.
Assume condition~\ref{relseq:a}.
By \Cref{thm:compact-open},
$\metfam{K}$
has a common upper bound.
By \Cref{lem:dominated-closure} and \Cref{prop:pointwise-hull},
$\metfam{H}$
is the closure of
$\metfam{K}$
in
$(\Met(X),\tco)$.
By \Cref{lem:separable-hull},
$(\metfam{H},\tco)$
is compact and metrizable.
Thus every sequence in
$\metfam{K}$
has a subsequence converging in
$\tco$
to an element of
$\metfam{H}\subseteq\Met(X)$.
This proves condition~\ref{relseq:b}.

Conversely,
assume condition~\ref{relseq:b}.
We first show that
$\rstr{\metfam{K}}{C^2}$
is totally bounded for each compact subset
$C$
of
$X$.
For the sake of contradiction,
suppose that for some compact set
$C\subseteq X$
the family
$\rstr{\metfam{K}}{C^2}$
is not totally bounded with respect to
$\uniformdist{C}$.
Then for some
$\varepsilon>0$
the family
$\rstr{\metfam{K}}{C^2}$
has no finite
$\varepsilon$-net.
Take
$d_0\in\metfam{K}$.
Once
$d_0,\ldots,d_n$
have been chosen,
the set
$\{\rstr{d_i}{C^2}\mid 0\le i\le n\}$
is not an
$\varepsilon$-net
of the family of restrictions.
We can therefore choose
$d_{n+1}\in\metfam{K}$
such that
\[
 \min_{0\le i\le n}\uniformdist{C}(\rstr{d_{n+1}}{C^2},\rstr{d_i}{C^2})\ge\varepsilon.
\]
By condition~\ref{relseq:b},
some subsequence
$\{d_{n_j}\}_{j\in\indices}$
of the resulting sequence converges in
$\tco$
to some
$q\in\Met(X)$.
Hence
\[
 \lim_{j\to\infty}\uniformdist{C}(\rstr{d_{n_j}}{C^2},\rstr{q}{C^2})=0.
\]
Thus
$\{\rstr{d_{n_j}}{C^2}\}_{j\in\indices}$
is a Cauchy sequence with respect to
$\uniformdist{C}$.
On the other hand,
by construction,
for all
$j<k$
we have
\[
 \uniformdist{C}(\rstr{d_{n_j}}{C^2},\rstr{d_{n_k}}{C^2})\ge\varepsilon,
\]
a contradiction.
Hence each family of restrictions is totally bounded,
so
$\metfam{K}$
has a common upper bound by \Cref{prop:envelope}.

We next show that
$\metfam{H}\subseteq\Met(X)$.
By \Cref{lem:dominated-closure},
$\metfam{K}$
is dense in
$\metfam{H}$
in the topology
$\tco$.
Since
$X$
is separable,
$(\metfam{H},\tco)$
is metrizable by \Cref{lem:separable-hull}.
For each
$p\in\metfam{H}$
we can therefore take a sequence
$\{g_n\}_{n\in\indices}$
in
$\metfam{K}$
converging to
$p$
in
$\tco$.
By condition~\ref{relseq:b},
some subsequence
$\{g_{n_j}\}_{j\in\indices}$
converges in
$\tco$
to some
$q\in\Met(X)$.
Since
$(\CPM(X),\tco)$
is Hausdorff,
we have
$p=\lim_{j\to\infty}g_{n_j}=q$.
Thus
$\metfam{H}\subseteq\Met(X)$,
so by \eqref{eq:relative-closure} we have
$\metfam{H}=\cl_{(\Met(X),\tco)}(\metfam{K})$.
Since
$\metfam{H}$
is compact,
$\metfam{K}$
is relatively compact.
\end{proof}

For compactness we require the limit to belong to the family itself.
\begin{corollary}\label{cor:sequential-compact}
Let
$X$
be a separable metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
Then the following two conditions are equivalent.
\begin{equivconds}
\item\label{seq:a} \condname{Compactness} The family
$\metfam{K}$
is compact in
$(\Met(X),\tco)$.
\item\label{seq:b} \condname{A subsequence with limit in $\metfam{K}$} Every sequence in
$\metfam{K}$
has a subsequence converging in
$\tco$
to an element of
$\metfam{K}$.
\end{equivconds}
\end{corollary}
\begin{proof}[Proof of \Cref{cor:sequential-compact}]
Assume condition~\ref{seq:a}.
Since
$\metfam{K}$
is a compact subset of the Hausdorff space
$(\Met(X),\tco)$,
it is closed and relatively compact.
By \Cref{cor:sequential},
every sequence in
$\metfam{K}$
has a subsequence converging in
$\tco$
to an element of
$\Met(X)$.
The limit belongs to the closed set
$\metfam{K}$.
Thus condition~\ref{seq:b} holds.

Conversely,
assume condition~\ref{seq:b}.
Since a subsequence with limit in
$\metfam{K}$
also has its limit in
$\Met(X)$,
the family
$\metfam{K}$
is relatively compact by \Cref{cor:sequential}.
Thus
$\metfam{K}$
has a common upper bound by \Cref{thm:compact-open}.

By \Cref{lem:dominated-closure} and \Cref{prop:pointwise-hull},
$\metfam{H}=\ptcl{\metfam{K}}$
is the closure of
$\metfam{K}$
in
$(\Met(X),\tco)$.
By \Cref{lem:separable-hull},
it is compact and metrizable.
For each
$p\in \metfam{H}$
we can therefore take a sequence
$\{d_n\}_{n\in\indices}$
in
$\metfam{K}$
converging to
$p$
in
$\tco$.
By condition~\ref{seq:b},
some subsequence
$\{d_{n_j}\}_{j\in\indices}$
converges in
$\tco$
to some
$d\in\metfam{K}$.
By uniqueness of the limit,
we obtain
$p=\lim_{j\to\infty}d_{n_j}=d\in \metfam{K}$.
Thus
$\metfam{K}=\metfam{H}$
is compact.
\end{proof}

Every
$\sigma$-compact
metrizable space is separable.
Indeed,
if
$X=\bigcup_{j\in\indices}C_j$
with each
$C_j$
compact,
then each
$C_j$
has a countable dense subset
$S_j$
and
$\bigcup_{j\in\indices}S_j$
is countable and dense in
$X$.
Thus both \Cref{cor:sequential} and \Cref{cor:sequential-compact} apply to such spaces.

\subsection{Length metrics on locally compact spaces}
Finally,
we use lengths of curves to pass from lower bounds for individual pairs of points to a lower bound on the distance from a point to the complement of a neighborhood.

In a metric space
$\MetricSpace{X}{d}$,
we define the \emph{length} of a continuous curve
$\gamma\colon[0,1]\to X$
by
\[
 \curvelength{d}(\gamma)
 =\sup_{\substack{m\in\indices,\ m>0\\0=t_0<\cdots<t_m=1}}
   \sum_{i=0}^{m-1}d\bigl(\gamma(t_i),\gamma(t_{i+1})\bigr).
\]
We say that
$d$
is a \emph{length metric} if for all
$x,y\in X$
the infimum of
$\curvelength{d}(\gamma)$
over all continuous curves
$\gamma$
joining
$x$
to
$y$
is equal to
$d(x,y)$.

\begin{corollary}\label{cor:length}
Let
$X$
be a locally compact metrizable space and let
$\metfam{K}$
be a nonempty subset of
$\Met(X)$.
If each member of
$\metfam{K}$
is a length metric,
then the following two conditions are equivalent.
\begin{equivconds}
\item\label{length:a} \condname{Relative compactness} The family
$\metfam{K}$
is relatively compact in
$(\Met(X),\tco)$.
\item\label{length:b} \condname{A common upper bound and separation of points} The family
$\metfam{K}$
has a common upper bound and
$\inf_{d\in\metfam{K}}d(x,y)>0$
for any two distinct points
$x,y\in X$.
\end{equivconds}
\end{corollary}
\begin{proof}[Proof of \Cref{cor:length}]
Assume condition~\ref{length:a}.
By \Cref{thm:compact-open},
conditions~\ref{cond:upper} and~\ref{cond:finite-sep} hold.
For any two distinct points
$x,y\in X$,
put
$U=X\setminus\{y\}$.
Applying condition~\ref{cond:finite-sep} to the constant sequence
$y_j=y$,
we obtain
$\inf_{d\in\metfam{K}}d(x,y)\ge2^{-N}>0$
for some
$N\in\indices$.
This proves condition~\ref{length:b}.

Conversely,
assume condition~\ref{length:b} and let
$\rho$
be a common upper bound of
$\metfam{K}$.
By \Cref{thm:compact-open} and \Cref{lem:uniform-to-finite},
it suffices to prove condition~\ref{cond:sep}.
Fix
$x\in X$
and an open neighborhood
$U\ne X$
of
$x$.
By local compactness and regularity,
take an open set
$V$
such that
$x\in V\subseteq\cl_X(V)\subseteq U$
and
$\cl_X(V)$
is compact.

For every
$d\in\metfam{K}$
and
$y\notin U$,
the distance
$d(x,y)$
is finite and equals the infimum of
$\curvelength{d}(\gamma)$
over all curves
$\gamma$
joining
$x$
to
$y$.
Thus there exists such a curve of finite length.
Since
$x\in V$
and
$y\in X\setminus\cl_X(V)$,
every curve joining
$x$
to
$y$
meets
$\partial V=\cl_X(V)\setminus V$.
Indeed,
if the curve missed the boundary,
the two disjoint open sets
$V$
and
$X\setminus\cl_X(V)$
would separate its connected image.

Since
$U\ne X$,
it follows that
$\partial V$
is a nonempty compact set that does not contain
$x$.
Put
$C=\{x\}\cup\partial V$.
The metric
$\rstr{\rho}{C^2}\in\Met(C)$
is a common upper bound of
$\rstr{\metfam{K}}{C^2}$,
and for any distinct
$u,v\in C$
we have
$\inf_{d\in\metfam{K}}d(u,v)>0$.
Thus by \Cref{cor:compact-base},
the family
$\rstr{\metfam{K}}{C^2}$
is relatively compact in
$(\Met(C),\tuni)$.
Since
$\{x\}=C\cap V$
is open in
$C$,
applying condition~\ref{cond:sep} of \Cref{thm:uniform} to the neighborhood
$\{x\}$
of
$x$
in
$C$,
we obtain
\[
 b=\inf\{d(x,z)\mid d\in\metfam{K},\ z\in\partial V\}>0.
\]

Take any
$d\in \metfam{K}$
and
$y\notin U$.
For every curve
$\gamma$
joining
$x$
to
$y$,
there exists
$0<t<1$
with
$\gamma(t)\in\partial V$.
Using the sum for the partition
$0<t<1$,
we obtain
\[
 \curvelength{d}(\gamma)\ge d(x,\gamma(t))+d(\gamma(t),y)
 \ge b.
\]
Since this estimate holds for every curve joining
$x$
to
$y$,
taking the infimum of their lengths yields
\[
 d(x,y)=\inf_{\substack{\gamma(0)=x\\\gamma(1)=y}} \curvelength{d}(\gamma)\ge b.
\]
Since
$b>0$
is independent of
$d$
and
$y$,
we obtain condition~\ref{cond:sep}.
\end{proof}

\end{document}